\documentclass[11pt]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{booktabs,tabularx}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newtheorem{reading}[theorem]{Reading}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{evidence}[theorem]{Computational evidence}

\newcommand{\Hc}[1]{\cite[#1]{Hir17}}
\newcommand{\wpn}{\wp^{\mathrm{nega}}}
\newcommand{\wpp}{\wp^{\mathrm{posi}}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Inv}{\operatorname{Inv}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Cot}{\operatorname{Cot}}
\newcommand{\inn}{\operatorname{in}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cY}{\mathcal Y}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\xb}{\bar x}
\newcommand{\yb}{\bar y}

\title[Counterexamples in Hironaka's characteristic-$p$ preprint]
{Counterexamples to Hironaka's Characteristic-$p$ Resolution:
A Report On Queries to Frontier Agents}
\date{23 October 2026 (created); 27 October 2026 (revised)}

\begin{document}

\begin{abstract}
Created on 23 October 2026, this manuscript draws on a
\texttt{frontier-dump} investigation of Hironaka's proposed
positive-characteristic resolution method. Taylor Dupuy initiated the
queries during his talk \emph{How to Use AI in Mathematical Research
Effectively} at the University of Rochester Number Theory Seminar on
that date. The findings were synthesized with
\texttt{harvest-dumps} and developed into this manuscript with
\texttt{using-latexpowers}.
We examine the proposed positive-characteristic resolution mechanism of
\cite{Hir17}.  Its negative-degree pieces are the unit ideal at a
closed singular point where, for a common multiple $m$ of the generator
degrees, $\wp(E,m)$ contains an element of order $m$.  For the family
$x^p+y^n$, with $n>2p$ and $p\nmid n$,
the asserted transformation rule fails under the algebraic description
of the characteristic algebra.  With core focusing read by (44), the
fixed local chain and the $\check E$ or $\hat E$ reading of the
invariant, the length-one string agrees before and after the first
blowup.  With renewed chains and corresponding transported choices,
the corresponding strings agree along the resolution sequence under either
core-focusing reading.  The two
formulas for core focusing respectively retain the base-hiked exponent
and, when its Inv-max stratum is smooth and closed, forget it.  We give
characteristic-$2$ limits on tail enclosure and a shade increase at a
kangaroo point.  These calculations do not supply a decreasing
invariant or settle resolution.
The mathematical draft of this manuscript was
AI-generated by Claude Code (model \texttt{claude-opus-5-5}) from an
AI-generated research record; its proofs received only AI review, and no
human has checked them.
\end{abstract}

\maketitle
\begin{center}
\textbf{AI Generated}\qquad\textbf{PRINTED BY: Taylor Dupuy}
\end{center}

\noindent\emph{Origin.} This manuscript began with a prompt during Taylor
Dupuy's talk \emph{How to Use AI in Mathematical Research Effectively} at
the University of Rochester Number Theory Seminar on 23 October 2026.
The demonstration used \texttt{frontier-dump}, followed by
\texttt{harvest-dumps} and \texttt{using-latexpowers}, to investigate
Hironaka's preprint and present the counterexamples found.

\setcounter{tocdepth}{1}
\tableofcontents

%

\section{Introduction}\label{sec:intro}

Does the mechanism in Hironaka's proposed resolution of singularities in
positive characteristic \cite[\S1, pp.~2--4]{Hir17} supply an invariant
that decreases after its prescribed blowups?  The preprint builds a
characteristic algebra $\wp(E)$, adds negative-degree pieces, chooses
tail hypersurfaces, and compares invariant strings after ambient
reduction \cite[\S\S5, 9--10, 15--16]{Hir17}.  We test those steps at
the points where they are used.  This matters because the termination
argument requires strict descent; the order of the coefficient ideal in
the ambient reduction to $\{x=0\}$ decreases in the examples below,
but that order is absent from the proposed invariant.

\subsection*{Results in every characteristic}

The first obstruction occurs before any blowup.  It is natural to
expect the new negative-degree pieces to constrain an LL-chain.  In
fact the differential operators in their definition already produce
a unit.

\begin{theorem}[Negative degrees; Theorem~\ref{thm:nega}]
Let $\xi\in\Sing(E)$ be a closed point.  Let $m>0$ be divisible by
the degrees of a finite generating system of $\wp(E)$, and suppose
there is $g\in\wp(E,m)_\xi$ with $\ord_\xi g=m$, as in the preprint's
condition~(37).  For every $a>0$,
$\wpn(E,-a)_\xi=\cO_\xi$, and
$\tilde\wp(E,0)_\xi=\cO_\xi$.
\end{theorem}

The proof of Theorem~\ref{thm:nega} applies a Hasse derivative of
order equal to the order of a suitable power of the element supplied
by (37).  It works in every characteristic.  Consequently, the
condition in Hironaka's ``master key'' \cite[Thm.~9.2, p.~47]{Hir17}
is vacuous for an LL-head in this setting
(Corollary~\ref{cor:masterkey}); its version for a permissible centre
also uses the stated condition that the head parameter vanish along
that centre (Corollary~\ref{cor:masterkey}).  The expectation that the
negative-degree pieces transform by Eq.~(59) likewise fails:
Theorem~\ref{thm:59} gives $\wpn(E',-a)_{\xi'}=\cO_{\xi'}$ while its
claimed transform is the proper ideal $(y^a)$ for $E_n$ below.

For the second obstruction let $K$ be perfect of characteristic $p$,
and set $E_n=(x^p+y^n,p)$ on $\mathbb A^2_K$, where $n>2p$ and
$p\nmid n$.  All calculations of $\wp$ and of the edge invariant here
use the algebraic description of $\wp$ in
\cite[Thm.~4.4, p.~18]{Hir17}.  Hironaka attributes its asserted
agreement with the geometric description to his earlier work
\cite[p.~17]{Hir17}; the earlier paper was not checked here
(Remark~\ref{rem:disjunction}).  With this scope, the
edge invariant at the origin is $(2,1,p)$, not $(2,1,1)$:
$x\notin\wp(E_n,1)$ (Proposition~\ref{prop:invEk}).

\begin{theorem}[The local chain; Theorems~\ref{thm:1510},
\ref{thm:1664}, and~\ref{thm:1662}]
Let $n>2p$ with $p\nmid n$.  Use the algebraic description of
$\wp$, read core focusing by formula~(44), and use the admissible
local chain and representatives of Proposition~\ref{prop:chain}
under Readings~\ref{read:cot} and~\ref{read:Cot}.  Take the first
stabilisation of its singular loci, and interpret
$\Inv(\cY(i))$ as the invariant of $\check E(i)$ or of $\hat E(i)$.
Then $\Sing\cY(s)=\{0\}$ and $\dim\cY(s)=1$ for all $s$; the
Step~2 power containment and strict dimension drop asserted in
\cite[Thm.~15.10, pp.~79--80]{Hir17} fail.  Blowing up the terminal
plat $\{0\}$ leaves the transform $E_{n-p}$ singular at the origin
$\xi'$ of the chart $x=x'y$, contrary to
\cite[Thm.~16.6(4), p.~84]{Hir17}.  The length-one invariant string
is $((2,1,p))$ both at $0$ and at $\xi'$.
\end{theorem}

For the chosen chain, these assertions hold for every permitted
covering and cotangential generators (Proposition~\ref{prop:chain},
Theorem~\ref{thm:1510}); the claims about the terminal plat and
invariant string retain the readings stated in
Theorems~\ref{thm:1664} and~\ref{thm:1662}.  Under either core-focusing
reading, renewed chains with corresponding transported choices give
the same string at each point blown up in the resolution of $E_n$,
in readings~\eqref{item:rd-1} and~\eqref{item:rd-2}
(Corollary~\ref{cor:1613}).  This refutes strict descent for those
strings; it does not address the other two readings of
\ref{read:invY}.  The example itself resolves after
$\lfloor n/p\rfloor$ point blowups: the $y$-exponent drops by $p$
(Proposition~\ref{prop:geomEk}), and the coefficient-ideal order for
the ambient reduction to $Y=\{x=0\}$ drops by $p!$
(Proposition~\ref{prop:AREk}).  Neither quantity is a
component of the string used here.  The proposed strings therefore
cannot bound this resolution sequence as required by
\cite[Thm.~16.13, p.~87]{Hir17}.

The two printed prescriptions for core focusing do not agree.  The
following statements identify the obstruction independently of the
family $E_n$.

\begin{theorem}[Core focusing; Propositions~\ref{prop:44}
and~\ref{prop:43}]
For every maximum base-hiked ideal exponent $\hat E$, formula~(44) of
\cite[p.~30]{Hir17} gives $\check E\sim\hat E$ and
$\Sing(\check E)=\Sing(\hat E)$.  If its Inv-max stratum $\Sigma$
is smooth and closed, formula~(43) instead gives
$\check E\sim(I(\Sigma),1)$.
\end{theorem}

Formula~(44) retains the old singular locus because each term in its
intersection already contains $S(\hat E)$
(Proposition~\ref{prop:44}).  Formula~(43) takes the largest
characteristic algebra allowed by the smooth stratum, namely the Rees
algebra of $I(\Sigma)$ (Proposition~\ref{prop:43}).  It can therefore
forget the exponent that took several blowups to resolve; intersecting
$\hat E$ with $(I(\Sigma),1)$ does the same
(Remark~\ref{rem:43repair}).  Under the alternative reading~(43),
transformed members may improve, but renewed strings with
corresponding choices still agree at $0$ and $\xi'$
(Proposition~\ref{prop:43renewed}).

\subsection*{Characteristic-two limits and open questions}

The characteristic-$2$ examples locate further failures without
claiming the same conclusion in all characteristics.  It is natural
to expect the nonzero degree-one part of $\wp(\hat E)$ to have order
one at every singular point, as asserted in
\cite[Thm.~6.1, p.~29]{Hir17}; Proposition~\ref{prop:thm61}
refutes its second sentence at the origin of a monomial-curve example.
Under formula~(44), the same example has singular locus lying in no
smooth hypersurface germ at the origin, contrary to the claimed
enclosure by a tail (Proposition~\ref{prop:nar44} and
\cite[Thms.~10.3--10.4, p.~60]{Hir17}).  Under formula~(43) this
example does not settle enclosure; the corresponding assertion is
Question~\ref{q:enclosure}.  The preprint's proof gives a tail through
each point but does not establish one tail through the whole singular
locus (Remark~\ref{rem:10proofs}).

Hauser's kangaroo example \cite[\S G, p.~16]{Hau08} supplies a
different limit: at an equiconstant point in characteristic~$2$, the
shade rises from $2$ to $3$ (Example~\ref{ex:kangaroo}), so shade by
itself cannot replace the failed descent measure.  It is natural to
expect the edge data to jump along its cusp; under the algebraic
description of $\wp$, no element of $\wp(E,1)$ has order one at any
closed point of that cusp (Proposition~\ref{prop:kangaroo-edge}).
Whether the full invariant is constant there remains
Question~\ref{q:kangaroo}.  The example does not compute the full
invariant string at the kangaroo points
(Remark~\ref{rem:kangaroo-gap}).

Some limits concern the available text and the questions it leaves.
It is natural to expect a proofread preprint to have complete proofs;
in fact two proofs end incomplete (Observation~\ref{obs:truncated}).
Observation~\ref{obs:defects} also locates the false value identity in
H-Cor.~7.15, the reversed inclusion in the proof of H-Lem.~5.6,
fragments in H-Lemmas~3.14 and~5.9(4), ill-typed H-Definitions~4.14
and~4.18, the mismatched types in H-Thm.~14.6, the power/iteration
ambiguity in H-Remark~9.11, the definition of $s$ in H-Lemma~16.5,
and an unverified coefficient extraction in H-Theorems~8.6--8.7.
These are located defects, with the last item recorded without
verification; they do not replace the counterexamples above.

The corrected $E_5$ computation does not settle whether edge data
are always determined by a tangent cone
(Question~\ref{q:tangentcone}); non-increase of the $\wp$-based edge
invariant at exceptional points and smoothness of every terminal plat
also remain Questions~\ref{q:71} and~\ref{q:plat}.  In particular,
neither repairability of the full method nor impossibility of every
refinement follows from these calculations (Remark~\ref{rem:dichotomy}).
The needed canonical focusing construction and a strictly decreasing
invariant through kangaroo points remain
Questions~\ref{q:canonical} and~\ref{q:real}.

\subsection*{Organisation}

Section~\ref{sec:ai} gives the Software and AI assistance disclosure.
Section~\ref{sec:scope} fixes conventions and readings;
Section~\ref{sec:objects} records the objects used from the preprint.
Section~\ref{sec:tools} proves a valuative test, and
Section~\ref{sec:example} computes $E_n$.
Section~\ref{sec:nega} examines negative degrees;
Section~\ref{sec:focus} compares the two core-focusing formulas.
Section~\ref{sec:chain} constructs the local chain, and
Section~\ref{sec:mainI} tests its invariant after blowup.
Section~\ref{sec:kangaroo} tests residual order and edge data at a
kangaroo point; Section~\ref{sec:enclosure} examines containment in
tail hypersurfaces.  Section~\ref{sec:further} locates textual
defects; Section~\ref{sec:open} states open questions;
Section~\ref{sec:repairs} records local repairs and surviving
foundational parts.  Appendix~\ref{app:tokens} records token accounting.

\section{Software and AI assistance}\label{sec:ai}

\subsection{Methods: typesetting}
This article was assembled as LaTeX source, a bibliography and a PDF by
Claude Code agents on 23--24 October 2026.  A Codex desktop agent revised
the source and rebuilt the PDF on 26 October 2026.  The source map,
staged reviews, and computation outputs were retained with the project.
Compilation checks typesetting and cross-references; it does not verify
an argument.

An OpenAI Codex agent (GPT-6 family; exact runtime model identifier
unavailable) in Codex desktop revised the title, date, and opening
abstract paragraph on 27 October 2026 \cite{OpenAICodex}.

\subsection{Methods: agent management}
During Taylor Dupuy's University of Rochester Number Theory Seminar talk
\emph{How to Use AI in Mathematical Research Effectively} on 23 October
2026, a prompt initiated the investigation of \cite{Hir17}.  The
\texttt{frontier-dump} workflow
\cite[\href{https://github.com/tdupu/agent-skills/blob/0eb34a5cbaf8f68aed0365467e96bc6d8a7798a1/skills/frontier-dump/SKILL.md}{skill source}]{AgentSkills}
produced an adversarial research record with a literature-search
subagent.  A follow-up request to explain the counterexamples used
\texttt{harvest-dumps}
\cite[\href{https://github.com/tdupu/agent-skills/blob/0eb34a5cbaf8f68aed0365467e96bc6d8a7798a1/skills/harvest-dumps/SKILL.md}{skill source}]{AgentSkills}
and \texttt{using-latexpowers}
\cite[\href{https://github.com/tdupu/mathcity/blob/e9a249037bce38b7f360a348bdde97a6f7503ae0/subdomains/latex/skills/using-latexpowers/SKILL.md}{skill source}]{Mathcity}
to make this manuscript.  Claude Code
\cite[\href{https://claude.com/claude-code}{product page}]{ClaudeCode}
ran the original work:
\texttt{claude-fable-5-1} for the research record and
\texttt{claude-opus-5-5} for the manuscript and its AI reviewers.  On
26 October a Codex desktop agent
\cite[\href{https://openai.com/index/introducing-the-codex-app/}{product page}]{OpenAICodex}
based on GPT-6
revised the manuscript; its exact serving model identifier was not
exposed to this task.  No repository-specific \texttt{AI-POLICY.md} was
in force for this project.

\subsection{Methods: record keeping}
The project retains an internal source-to-claim map, frozen manuscript
versions, agent review reports, computation scripts and outputs, and AI
usage and token records.  The research record is cited as \cite{Dump};
the computational checks are cited as \cite{Checks}.  Those repository
materials may require access permission.  The material facts about
methods, findings and limits are stated here.  The available token
accounting is summarized in Appendix~\ref{app:tokens}.

\subsection{Methods: natural language proofs}
The \texttt{frontier-dump} record identified possible counterexamples
and defects in \cite{Hir17}; it was an AI research record, not a source of
mathematical authority.  The \texttt{harvest-dumps} agent read the
relevant passages of \cite{Hir17} and \cite{Hau08}, reconstructed the
arguments in this article, and generalized the main family to
$E_n=(x^p+y^n,p)$ under the hypotheses stated in the body.  The
algebraic description of $\wp$ and the chosen readings of ambiguous
preprint definitions remain explicit dependencies
(Remark~\ref{rem:disjunction} and Readings~\ref{read:cot}--\ref{read:invY}).
The 26 October Codex pass repaired the induction in
Proposition~\ref{prop:chain}, narrowed Theorem~\ref{thm:1510} to an
admissible representative chain, and narrowed Remark~\ref{rem:kangaroo-gap}.
These are AI-drafted mathematical changes, not human verification.
The abstract and introduction were drafted on 26 October by a fresh
Codex agent from a frozen copy of the settled body using
\texttt{write-introduction}
\cite[\href{https://github.com/tdupu/mathcity/blob/e9a249037bce38b7f360a348bdde97a6f7503ae0/subdomains/latex/skills/write-introduction/SKILL.md}{skill source}]{Mathcity}.
The earlier introduction was a placeholder; no earlier prose was used
as the new draft's input.

\subsection{Methods: adversarial reviews}
Separate Claude Code reviewer agents, each reporting
\texttt{claude-opus-5-5}, reviewed the outline, filled presentation and
integrated manuscript.  The outline was accepted in round~3; the
presentation in round~4 before restructuring and round~2 after it; and
the integrated version in round~3.  Those verdicts apply to the frozen
versions reviewed, not automatically to the 26 October changes.  A
separate Codex agent reviewed the affected proof chain on 26 October;
its findings led to the repairs just described.  All these reviews were
by AI agents.
A separate Codex agent reviewed the new introduction and abstract
against the frozen body in three rounds.  Its final verdict found no
remaining issue in that bounded comparison.  This was an AI review,
not a human check of the mathematics.

\subsection{Methods: AI assisted computations}
The original research agent used SageMath~10.8
\cite[\href{https://www.sagemath.org}{project page}]{SageMath} and
Python~3.13.7
\cite[\href{https://docs.python.org/3.13/}{documentation}]{Python}
to check examples \cite{Dump}.  The manuscript agent ran three
further SageMath~10.8 scripts \cite{Checks}: an integral-closure check
in characteristic~$2$, numerical checks for $p=2,3,5,7$, and checks
of the kangaroo and Narasimhan examples.  The computations corroborate
specified finite cases; they do not prove the universal statements.
The body supplies hand derivations for computations it uses as proof,
except Example~\ref{ex:nar}\eqref{item:nar-eq}, which is used only in
Remark~\ref{rem:narasimhan-10}.

\subsection{Methods: AI statement}
This Software and AI assistance section was drafted by a Claude Code
agent using \texttt{claude-opus-5-5} on 23 October 2026 and revised by
a Codex desktop agent based on GPT-6 on 26 October 2026 under the
\texttt{using-latexpowers} disclosure workflow.  Taylor Dupuy chose its
placement after the introduction; that choice is not a mathematical or
citation check.  No human check of this section or of the mathematics
has been recorded.  Agents are not authors or mathematical warrants;
responsibility for every argument, result and citation rests with the
human who prints the manuscript.
The 26 October revision used the \texttt{write-materials-and-methods}
layout and disclosure procedure
\cite[\href{https://github.com/tdupu/mathcity/blob/e9a249037bce38b7f360a348bdde97a6f7503ae0/subdomains/latex/skills/write-materials-and-methods/SKILL.md}{skill source}]{Mathcity}.
Its account is AI-drafted, and Taylor's placement choice did not
constitute human review or acceptance of its content.

\subsection{Proofreading and adversarial review}
The AI review corrected the research record's claim that
$x\in\wp((x^2+y^5,2),1)$ (Proposition~\ref{prop:invEk}), found a second
tail $x+y^2$ for $E_5$ (Example~\ref{ex:chainE5}), and separated the
two readings of core focusing (Propositions~\ref{prop:44} and
\ref{prop:43}).  The 26 October check found that containment in $(c)$
did not imply order~$p$ along $c=0$; Theorem~\ref{thm:1510} now tests
the power containment $(c)^p$ actually used in \cite[Thm.~15.10,
Step~2, p.~80]{Hir17}.  It also found that the former induction in
Proposition~\ref{prop:chain} had not established its claim for every
stage, and that a claim about appending shade to the full invariant
was unsupported.  The revised proposition gives an induction for an
explicit admissible chain, and Remark~\ref{rem:kangaroo-gap} states the
remaining limit.

\subsection{Literature review}
The manuscript agent opened the local copy of \cite{Hir17} and read the
passages on which the counterexamples depend.  It opened
\cite{Hau08}, version~2, for the kangaroo example and related context.
The original Moh paper \cite[Stability Thm., p.~966]{Moh87} was opened
and its bound checked.  The Narasimhan papers
\cite{Nar83a,Nar83b} were not opened.  \cite{Hir03} is cited as
\cite{Hir17} cites it, and was not opened.  The polynomial of
Example~\ref{ex:nar} was not located in an opened Narasimhan source.
Reception facts in the research record's bounded search were not
reopened by the manuscript agent.  No human source audit is recorded.

\subsection{AI findings and procedure}
The starting material was Hironaka's human-authored preprint
\cite{Hir17}.  The 23 October \texttt{claude-fable-5-1} Claude Code
\texttt{frontier-dump} produced thirteen negative findings
\cite[report \S6]{Dump}; the \texttt{claude-opus-5-5} Claude Code
\texttt{harvest-dumps} checked, corrected and presented all thirteen
below.  Two inherited claims were corrected rather than repeated.
The numbered destinations state the mathematical scope and proofs.
\begin{enumerate}[label=(\arabic*)]
\item The negative-degree algebra was expected to carry new information;
  it is the unit ideal at singular points (Theorem~\ref{thm:nega}).
\item Its claimed transformation rule fails for $E_n$ under the
  algebraic description of $\wp$ (Theorem~\ref{thm:59}).
\item The ``master key'' was expected to constrain tails; its condition
  is vacuous (Corollary~\ref{cor:masterkey}).
\item The proposed invariant was expected to drop after blowup; it
  remains constant along the specified chain under the stated readings
  (Theorem~\ref{thm:1662} and Corollary~\ref{cor:1613}).
\item Blowing up the terminal plat was expected to remove singular
  points over it; a transformed member remains singular
  (Theorem~\ref{thm:1664}\eqref{item:1664-a}).
\item Stabilisation was expected to force the Step~2 divisibility and a
  strict dimension drop; the specified chain violates both
  (Theorem~\ref{thm:1510}).
\item The two definitions of core focusing were expected to agree; (44)
  returns the base-hike and (43) forgets it
  (Propositions~\ref{prop:44} and~\ref{prop:43}).
\item The second sentence of H-Theorem~6.1 is false in the
  characteristic-$2$ example (Proposition~\ref{prop:thm61}).
\item Narasimhan's example does not directly settle the enclosure claim
  under (43), but under (44) gives the stated incompatibility
  (Proposition~\ref{prop:nar44} and Question~\ref{q:enclosure}).
\item The research record's proposed edge elements on the kangaroo
  cusp were false; the corrected edge statement is
  Proposition~\ref{prop:kangaroo-edge}, while the shade increase is
  Example~\ref{ex:kangaroo}.
\item The research record expected $x\in\wp(E_5,1)$ and an invariant
  $(2,1,1)$; the valuative test gives $(2,1,2)$ instead
  (Proposition~\ref{prop:invEk}).  The tangent-cone question remains
  open (Question~\ref{q:tangentcone}).
\item Repairable versus demonstrably irreparable was a false
  dichotomy; the surviving problem is Question~\ref{q:real}
  (Remark~\ref{rem:dichotomy}).
\item Acknowledged proofreading was expected to imply a complete
  preprint text; two proofs end mid-sentence and other located defects
  remain (Observations~\ref{obs:truncated} and~\ref{obs:defects}).
\end{enumerate}
All thirteen findings are carried; none is omitted.  The 26 October
Codex agent did not create an additional counterexample: it corrected
the scope and proof of the chain results.

\subsection{Provenance}
For the failures of specific statements of \cite{Hir17}, the comparison
is with the definitions and claims at the pinpoint locators attached to
each body statement; the research record's bounded literature search
found no published analysis of those precise steps \cite[report \S7]{Dump}.
This is not a claim of novelty or an exhaustive search.  The
characteristic-$2$ shade jump and Moh's bound are compared directly
with \cite[pp.~4, 6--8, 16--17]{Hau08}; the present calculation states
what is needed from that source.  The alleged geometric/algebraic
agreement for $\wp$ comes from \cite[Thm.~4.4, p.~18]{Hir17}, which
cites the unopened \cite{Hir03}; Remark~\ref{rem:disjunction} records
the resulting conditional scope.
The primary Narasimhan texts have not been independently checked.

\subsection{Due diligence}
The related \texttt{frontier-dump} for this project is the 23 October
2026 adversarial review \cite{Dump}; its thirteen negative findings
were mapped into this article, with the corrections above.  No other
research dump is used as evidence for the mathematical claims here.
The source map and AI review reports are retained internally; they are
not substitutes for the arguments in the paper.

\subsection{Formalization}
No result in this paper was formalized in Lean or another proof
assistant.  The SageMath checks are finite computations, and the proof
reviews were natural-language AI reviews.  No human has checked the
proofs, computations or citations.

\section{Scope, conventions and readings}\label{sec:scope}

The object of study is the preprint \cite{Hir17}.  It defines a
characteristic algebra $\wp(E)$ of an ideal exponent $E$, extends it by
parts $\wpn$ of negative degree, builds from these ``LL-chains'' whose
last members (``tails'') are meant to replace hypersurfaces of maximal
contact, and uses the tails to define a descending chain of ambient
reductions (``CotAR-schemes'') whose last singular locus, the
``terminal plat'' $\nabla$, is the next centre of blowup.  Main
Theorem~I \Hc{Thm.~16.6, p.~84} asserts that blowing up $\nabla$ lowers
an invariant, and Main Theorems~II--III \Hc{Thms.~16.13--16.14, p.~87}
conclude resolution by repeating this.  We show by explicit examples
that the steps listed in Table~\ref{tab:summary} fail.

\subsection*{Conventions}
$K$ is a perfect field of characteristic $p>0$, $Z$ is a smooth
irreducible $K$-scheme, written $\dim Z$ for its dimension (the
preprint's $n$; we reserve $n$ for the exponent in the family of
\S\ref{sec:example}), and $\cO=\cO_{Z,\xi}$ is the
local ring at a closed point $\xi$, with maximal ideal $\mathfrak m$.
A locator ``\Hc{p.~$N$}'' refers to the printed page $N$ of
\cite{Hir17}; in the copy we used, printed and PDF page numbers agree.
For a multi-index $\beta$ we write $\partial^{(\beta)}$ for the Hasse
derivative with respect to a regular system of parameters, so
$\partial^{(\beta)}x^\gamma=\binom{\gamma}{\beta}x^{\gamma-\beta}$
\Hc{Eq.~(8), p.~9}.  For $h\in\cO$, $\ord h=\ord_\xi h$ is its order and
$\inn h$ its initial form in $\operatorname{gr}_{\mathfrak m}\cO$.
A theorem-type or section number with the prefix ``H-'', such as
H-Thm.~9.2 or H-\S10, refers to \cite{Hir17}; unprefixed such numbers
refer to this paper.  Equation numbers between (35) and (129), such as
(43), (44) and (59), are the preprint's; our own displays are numbered
(1)--(3).  Throughout, a
refuted expectation is introduced in the form ``it is natural to expect
$X$; in fact $Y$''.

\subsection*{Readings}
Some definitions of \cite{Hir17} do not typecheck as printed, and some
admit more than one reading.  We fix readings in
Readings~\ref{read:cot}, \ref{read:check}, \ref{read:Cot}
and~\ref{read:invY}.  Each
counterexample below says which readings it uses, and where a result
holds under every reading we say so.

\begin{table}[ht]
\centering
\small\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}@{}}
\toprule
Statement of \cite{Hir17} & Status here & Where\\
\midrule
$\wpn$ (H-Def.~5.1, p.~25) carries information & $\wpn=\cO$ at singular points, any $p$ & Thm.~\ref{thm:nega}\\
Master key H-Thm.~9.2 (p.~47), H-Thm.~9.3 & vacuous, any $p$ & Cor.~\ref{cor:masterkey}\\
H-Thm.~7.8, Eq.~(59) (p.~37) & false for $E_n$, any $p$ & Thm.~\ref{thm:59}\\
Core focusing (43), (44) (p.~30) & (44) returns $\hat E$; (43) returns $(I(\Sigma),1)$; any $p$ & Props.~\ref{prop:44}, \ref{prop:43}\\
H-Thm.~6.1, second sentence (p.~29) & false (char.~$2$) & Prop.~\ref{prop:thm61}\\
H-Thm.~15.10(2) and Step~2 (pp.~79--80) & power containment fails for the stated chain; dimension does not drop under the first-stabilisation convention & Thm.~\ref{thm:1510}\\
Main Thm.~I, H-Thm.~16.6(2),(4); H-Cor.~16.9 (pp.~84--85) & false for $E_n$ under (44), any $p$; under (43), (4) may hold but the renewed string does not drop & Thms.~\ref{thm:1664}, \ref{thm:1662}, Rem.~\ref{rem:43-transformed}\\
Main Thm.~II, H-Thm.~16.13 (p.~87): proposed descent & the stated invariant does not decrease for $E_n$ under the readings fixed here & Cor.~\ref{cor:1613}\\
Residual order alone as a descent measure & increases (kangaroo, char.~$2$) & Ex.~\ref{ex:kangaroo}\\
H-\S10: $\Sing(\check E)\subset$ tail (H-Thms.~10.3--10.6) & false under (44) (char.~$2$); open under (43) & Prop.~\ref{prop:nar44}\\
\bottomrule
\end{tabularx}
\caption{Summary of the statements of \cite{Hir17} examined here.}
\label{tab:summary}
\end{table}

\section{The objects of the preprint}\label{sec:objects}

We state the definitions of \cite{Hir17} that we use, in its notation,
with locators.  Where we simplify, we say so.

\subsection{Ideal exponents and infinitely near singularities}

\begin{definition}[{\Hc{\S2.1, p.~4; Def.~2.1, p.~5; Defs.~2.4--2.5, p.~6}}]\label{def:ie}
\leavevmode
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item An \emph{ideal exponent} on $Z$ is a pair $E=(J,b)$ of a nonzero
  coherent ideal $J\subset\cO_Z$ and an integer $b>0$.
\item Its \emph{singular locus} is $\Sing(E)=\{\xi\in Z:\ord_\xi J\ge b\}$.
\item A blowup $\pi\colon Z'\to Z$ is \emph{permissible} for $E$ if its
  centre $D$ is a closed smooth irreducible subscheme of $\Sing(E)$.
\item The \emph{transform} of $E$ by a permissible $\pi$ is $E'=(J',b)$,
  where $J\cO_{Z'}=I(D)^bJ'$ and $I(D)$ is the ideal of $D$.
\item An \emph{LSB} over $Z$ is a finite sequence of blowups
  $Z_{r}\to U_{r-1}\subset Z_{r-1}\to\dots\to U_0\subset Z_0=Z$, each
  $U_i$ open and each centre $D_i\subset U_i$ smooth irreducible closed.
\item $S(E)$ is the collection, over all finite systems $t$ of
  indeterminates, of the LSBs over $Z[t]=Z\times_K\operatorname{Spec}K[t]$
  that are permissible (at every step) for $E[t]=(J\cO_{Z[t]},b)$.
\end{enumerate}
\end{definition}

The preprint writes $E_1\subset E_2$ for $S(E_1)\subset S(E_2)$
\Hc{\S4.3.1, p.~24}, and asserts
\begin{equation}\label{eq:35}
S(E_1)=S(E_2)\iff\wp(E_1)=\wp(E_2)\qquad\text{\Hc{Eq.~(35), p.~25}}.
\end{equation}
We write $E_1\sim E_2$ when $S(E_1)=S(E_2)$.

\begin{definition}[{\Hc{\S4.3.1, p.~24; Eq.~(13), p.~11}}]\label{def:cap}
\leavevmode
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item The \emph{intersection} of $E_1=(J_1,b_1)$ and $E_2=(J_2,b_2)$ is
  $E_1\cap E_2=(J_1^{b_2}+J_2^{b_1},b_1b_2)$.
\item For a smooth closed $Y\subset Z$ with ideal $I(Y)$, the ideal
  exponent $E\{Y\}$ is characterised by $S(E\{Y\})=S(E)\cap S(I(Y),1)$.
\end{enumerate}
\end{definition}

We use $S(E_1\cap E_2)=S(E_1)\cap S(E_2)$; this holds because
$\ord(J_1^{b_2}+J_2^{b_1})\ge b_1b_2$ exactly when $\ord J_1\ge b_1$ and
$\ord J_2\ge b_2$, at every point of every transform.  In particular
$E\{Y\}\sim E\cap(I(Y),1)$.

\subsection{Differential operators}
$\Diff^{(m)}_Z$ is the $\cO_Z$-module of differential operators of
order $\le m$ \Hc{\S3.1.1, p.~7}.  At $\xi$ it is free on the Hasse
derivatives $\partial^{(\beta)}$ with $|\beta|\le m$
\Hc{Rem.~3.5, p.~9}.  For an ideal $J$, $\Diff^{(m)}J$ is the ideal
generated by the $\partial(h)$ with $\partial\in\Diff^{(m)}$ and $h\in J$;
by the Leibniz rule it is generated by the $\partial^{(\beta)}h$ with
$|\beta|\le m$ and $h$ running over generators of $J$.  An operator of
order $\le m$ lowers orders by at most $m$.

\subsection{The characteristic algebra}

\begin{definition}[{\Hc{p.~17; Thm.~4.4, p.~18}}]\label{def:wp}
Let $E=(J,b)$ and let $\mathrm{Bl}(Z)^*=\bigoplus_{d\ge0}\cO_Z T^d$.
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item (\emph{Geometric definition.}) $\wp(E,a)$, $a>0$, is the union of
  the ideals $I$ with $S(I,a)\supset S(E)$.
\item (\emph{Algebraic definition.}) $\wp(E)=\bigoplus_d\wp(E,d)T^d$ is
  the integral closure in $\mathrm{Bl}(Z)^*$ of the $\cO_Z$-subalgebra
  $A(E)$ generated by the ideals $(\Diff^{(j)}J)\,T^{b-j}$, $0\le j<b$.
\end{enumerate}
\end{definition}

The preprint states that the two definitions agree when $K$ is perfect,
citing \cite{Hir03} \Hc{p.~17}; we have not checked this.  All our
computations of $\wp$ use the algebraic definition~(b), which the
preprint restates as H-Theorem~4.4.  The geometric definition is used
only in Proposition~\ref{prop:44}, where the preprint's own formula~(44)
is phrased in terms of~$S$.  We also use two statements of
\cite{Hir17}: $\Diff^{(\mu)}\wp(E,a)\subset\wp(E,a-\mu)$ for
$0\le\mu<a$ \Hc{Thm.~4.1(2), p.~17}, and
\begin{equation}\label{eq:45}
\wp(E,a)\subset\wp(E,c)\quad\text{for integers }a>c\ge0\qquad\text{\Hc{Thm.~4.5, p.~18}}.
\end{equation}
With Definition~\ref{def:wp}(b), H-Theorem~4.5 follows because the
degree-$e$ part of $A(E)$ lies in its degree-$(e-1)$ part: we have
$\Diff^{(j)}J\subset\Diff^{(j+1)}J$, and $\Diff^{(j+1)}J$ sits in degree
$b-j-1$.  So an integral equation for $hT^a$ over $A(E)$ is also one for
$hT^{a-1}$.  (With Definition~\ref{def:wp}(a) it follows from
$I'_c=I(D)^{a-c}I'_a$ for the transforms of $(I,c)$ and $(I,a)$.)

\subsection{Edge data and the invariant}

\begin{definition}[{\Hc{Eq.~(21), p.~18; items (6)--(8), p.~19; Def.~4.9, p.~20; Eq.~(34), p.~24}}]\label{def:edge}
Let $\xi\in\Sing(E)$ be a closed point and choose a regular system of
parameters $z$ of $\cO$, with images $\bar z$ in
$\operatorname{gr}_{\mathfrak m}\cO\cong\kappa(\xi)[\bar z]$.
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item The \emph{edge algebra} $\bar\wp(E)(\xi)$ is the image of
  $\wp(E)_\xi$ in $\kappa(\xi)[\bar z]$ under
  $hT^d\mapsto$ (class of $h$ in $\mathfrak m^d/\mathfrak m^{d+1}$).  Its
  degree-$d$ part consists of the initial forms of the elements of
  $\wp(E,d)_\xi$ of order exactly $d$, together with $0$.
\item The edge algebra generates a homogeneous ideal $G$ of
  $\kappa(\xi)[\bar z]$.  Its minimal homogeneous generators
  $\bar g_1,\dots,\bar g_r$, chosen from the lowest degree up, lie in $\rho^{e_j}(\kappa(\xi)[\bar z])$
  and have degrees $q_j=p^{e_j}$ \Hc{item~(8), p.~19}.  Since
  $\kappa(\xi)$ is perfect, each $\bar g_j$ is the $p^{e_j}$-th power of a
  linear form.  Homogeneous lifts
  $g_j\in\wp(E,q_j)$ are the \emph{edge data} of $E$ at $\xi$.
\item The \emph{edge invariant} is $\Inv_\xi(E)=(\dim Z,\,\dim Z-r,\,q_1,\dots,q_r)$,
  ordered lexicographically.  $E$ is \emph{edge-trivial} at $\xi$ if
  $r=0$, and then $\Inv_\xi(E)=(\dim Z,\dim Z)$.
\end{enumerate}
\end{definition}

The preprint gives the edge algebra both as a graded algebra and as an
ideal of $\kappa(\xi)[\bar z]$ \Hc{pp.~18--20}.  We use only the
minimal generators of the ideal $G$ that it generates, which is how
$r$ and the $q_j$ are defined \Hc{items (6)--(7), p.~19}.  Every
element of $\wp(E,d)_\xi$ has order at least $d$ (Lemma~\ref{lem:sing}
below).

\begin{reading}[cotangent module]\label{read:cot}
As printed \Hc{Def.~4.14, Eq.~(29), p.~22},
$\operatorname{cot}(E,\ell)_\xi$ is the set of $p^\ell$-th roots of
elements of
$\rho^\ell(\mathrm{Bl}(Z,1))\cap\wp(E,p^\ell)+\mathfrak m\,\mathrm{Bl}(Z,p^\ell)$,
where $\rho$ is Frobenius.  Since $\mathrm{Bl}(Z,p^\ell)=\cO$ as a module
\Hc{Def.~2.2, p.~5}, this makes $\operatorname{cot}(E)_\xi=\mathfrak m$.
The global version \Hc{Def.~4.18, Eq.~(31), p.~23} has the same defect,
with $I(\Sing E)$ in place of $\mathfrak m$.  We read
$\mathfrak m^{p^\ell+1}$ for $\mathfrak m\,\mathrm{Bl}(Z,p^\ell)$ and
$I(\Sing E)^{(p^\ell+1)}$ for $I(\Sing E)\,\mathrm{Bl}(Z,p^\ell)$.  Then
$y\in\operatorname{cot}(E)_\xi$ with $\ord y=1$ means $\bar y^{p^\ell}\in G$
for $\ell\gg0$.  The \emph{cotangent vector space}
$v(E)_\xi=\operatorname{cot}(E)_\xi\bmod\mathfrak m^2$
\Hc{Def.~4.15, p.~22} is then spanned by the $\bar y$ with
$\bar y^{p^\ell}\in G$.
\end{reading}

\subsection{Base-hike and core focusing}

\begin{definition}[{\Hc{\S6.1, p.~29; Eqs.~(43)--(44), p.~30}}]\label{def:hike}
Let $E=(J,b)$.
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item The \emph{maximum base-hike} is $\hat E=(J,d)$, where $d$ is the
  maximum of $\ord_\xi J$ over the closed points $\xi\in\Sing(E)$.
\item Let $\Inv_{\max}$ be the lexicographic maximum of $\Inv_\xi(\hat E)$
  over the closed points of $\Sing(\hat E)$, and let $\Sigma$ be the set
  of closed points where it is attained (the \emph{Inv-max stratum}).
\item (Eq.~(43).) The \emph{core-edge focusing} $\check E$ is an ideal
  exponent with $\wp(\check E)\supset\wp(\hat E)$ and $\Sing(\check E)=\Sigma$
  whose $\wp(\check E)$ is maximal under these conditions.
\item (Eq.~(44).) Alternatively, with $\Inv_{\max}=(\dim Z,\dim Z-r,q_1,\dots,q_r)$,
  ``pick any $\check E$ such that''
  $S(\check E)=\bigcap_{i\le r}S(\wp(\hat E,q_i),q_i)\cap S(\hat E)$.
\end{enumerate}
\end{definition}

\begin{reading}[core focusing]\label{read:check}
The preprint presents (c) and (d) as two definitions of the same object.
They are not (Propositions~\ref{prop:44} and~\ref{prop:43}).  Unless we
say otherwise we read $\check E$ by~(d); for the examples of
\S\S\ref{sec:chain}--\ref{sec:mainI} this reading also satisfies the
condition $\Sing(\check E)=\Sigma$ of~(c).  We treat~(c) separately in
Proposition~\ref{prop:43} and Proposition~\ref{prop:43renewed}.
\end{reading}

\subsection{The negative-degree part}

\begin{definition}[{\Hc{Def.~5.1, Eq.~(36), p.~25; Rem.~5.5, Eq.~(37), p.~26}}]\label{def:nega}
Let $E$ be an ideal exponent and let $m>0$ be divisible by the degrees
of a finite system of generators of $\wp(E)$.  For $a\in\mathbb Z$ put
\[
\tilde\wp(E,-a)=\sum_{d\in\mathbb Z,\ dm\ge|a|}\Diff^{(dm+a)}\,\wpp(E,dm),
\qquad \wpp(E,c)=\wp(E,c)\ (c>0),
\]
and $\wpn(E,-a)=\tilde\wp(E,-a)$ for $a>0$.  The preprint assumes,
``from now on throughout this section'' and in its later uses, that at
every closed point $\xi\in\Sing(E)$
\begin{equation*}\label{eq:37}
\text{there is } g\in\wp(E,m)_\xi \text{ with } \ord_\xi g=m. \tag{37}
\end{equation*}
It states that (37) holds for $E=\hat E$ and $E=\check E$
\Hc{p.~26; Rem.~7.7, p.~36}.
\end{definition}

The value of $\wpn(E,-a)$ does not depend on the choice of $m$
\Hc{p.~28}.  We also record the preprint's criterion
\Hc{Thm.~6.3, p.~30}: if $g\in\wp(E,q)_\xi$ satisfies (37) with $m=q$,
then $0\ne f\in\cO_\xi$ lies in $\wpn(E,-a)_\xi$ if and only if
$g^{p^\ell}f\in\wp(E,qp^\ell-a)$ for all $\ell\gg1$.

\subsection{LL-chains and tails}
We need only the following special case.  An \emph{LL-head} of order
$q=p^e$, $e>0$, at $\xi\in\Sing(\check E)$ is an element
$g=y^q+\varepsilon\in\wp(\check E,q)$ with $\ord y=1$ and
$\ord\varepsilon>q$ \Hc{Def.~6.12, Eq.~(52), p.~33}.  An \emph{LL-chain}
headed by $g$ is a sequence $g=g(0),g(1),\dots,g(e)$ with
\[
g(i)=g(i+1)^p+h(i),\qquad \ord g(i)=p^{e-i},\qquad \ord h(i)>p^{e-i},
\]
where each $h(i)$ is a ``differentiation-product'' of $\varepsilon(i)$
taken from a set $\mathcal E(g(i),p^{e-i})\subset\wpn(\check E)$, and
$\ord g(e)=1$ \Hc{Eqs.~(83)--(84), pp.~54--55}.  The \emph{tail} is
$g(e)$, and the \emph{tail hypersurface} is $\{g(e)=0\}$
\Hc{Defs.~9.20--9.21, p.~56}.  The operators producing $h(i)$ are listed
case by case in \Hc{Lem.~9.6, Rems.~9.9--9.11, pp.~50--51}; for instance,
in ``case~(I)'' of \Hc{Rem.~9.9, p.~51} a monomial
$\varepsilon=u_0x^{\alpha+p\beta+q\gamma_0}$ with $|q\gamma_0|\ge 2q$
gives
$H^\flat(\varepsilon)=u_0^{-1}\partial^{(\alpha+p\beta)}(\varepsilon)\,
\partial^{(q\gamma_0)}(\varepsilon)$.

\subsection{Ambient reduction, CotAR-schemes and the terminal plat}

\begin{definition}[{\Hc{Thm.~3.10, p.~10}}]\label{def:AR}
For $E=(J,b)$ put $b^\sharp=b!$ and
\[
J^\sharp=\sum_{j=0}^{b-1}(\Diff^{(j)}J)^{b^\sharp/(b-j)}.
\]
For a smooth
$W\subset Z$ the \emph{ambient reduction} of $E$ to $W$ is
$F=E(W)=(J^\sharp\cO_W,b^\sharp)$.  By \Hc{Thm.~3.10} an LSB with all
centres in the strict transforms of $W[t]$ lies in $S(E)$ if and only
if the induced LSB of $W[t]$ lies in $S(F)$.
\end{definition}

\begin{definition}[{\Hc{Defs.~15.1, 15.5, 15.7, 15.8, 15.12, pp.~74--80}}]\label{def:Y}
Let $E=E(0)$.
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item An \emph{AR-scheme} $\cY=\{(V_j,F_j,Y_{ji})\}$ consists of open sets
  $V_j$, ideal exponents $F_j$ on $V_j$, and smooth closed $Y_{ji}\subset V_j$
  of a common dimension, with ambient reductions $F_j(Y_{ji})$.  Its
  singular locus is $\Sing(\cY)=\bigcap_{j,i}\Sing(F_j(Y_{ji}))$
  (Eq.~(124), p.~78).
\item The \emph{CotAR-scheme} $\cY(s)=\cY(E(s))$ takes
  $F_j=\check E(s)|_{V_j}$ and $Y_{ji}=\{c(ji)=0\}$ for a finite system of
  generators $c(ji)$ of $\Cot(\check E(s))$ on $V_j$ inducing a basis of
  the cotangent space.  Here $\Cot(\check E)$ is the module generated by
  the tails of the LL-chains of $\check E$ \Hc{Def.~13.2, p.~67;
  Cor.~14.3, p.~69}.  Its dimension is
  $\dim\cY(s)=\dim Z-\operatorname{rank}v(\check E(s))$.
\item $E(s+1)$ is defined by
  $S(E(s+1))=S(\check E(s))\cap S(\Cot(\check E(s)),1)$, and then
  $E(s+1)\to\hat E(s+1)\to\check E(s+1)\to\cY(s+1)$.  This is the chain
  $\cY(0)\rightsquigarrow\cY(1)\rightsquigarrow\cdots$ of Eq.~(122).
\item If $t$ is the index with
  $\Sing\cY(t-1)\supsetneq\Sing\cY(t)=\Sing\cY(t+k)$ for all $k\ge1$, the
  \emph{terminal plat} is $\nabla=\Sing\cY(t)$ \Hc{Thm.~15.10,
  Def.~15.12, p.~80}.
\end{enumerate}
\end{definition}

The preprint lets one choose the covering and the cotangential
generators $c(ji)$ (``choose any'', \Hc{Def.~15.8(3), p.~78}).  The
module $\Cot(\check E)$ itself is determined by $\check E$
\Hc{Def.~13.2, p.~67; Thm.~9.29, p.~59}, but its definition passes through
the GLUED operators of H-\S\S11--13, which we do not reproduce.  We use only
the following two properties.

\begin{reading}[cotangent generators]\label{read:Cot}
$\Cot(\check E)_\xi$ contains the tail of every LL-chain of $\check E$ at
$\xi$.  This is our reading of \Hc{Eq.~(106), p.~67}, together with
\Hc{Eq.~(108), p.~69}, which places tails in $T(\check E)$, and
\Hc{Thm.~9.29, p.~59}.  The class mod $\mathfrak m^2$ of
every element of $\Cot(\check E)_\xi$ lies in $v(\check E)_\xi$
\Hc{Cor.~14.3, Eq.~(109)}.  Hence, if $v(\check E)_\xi=K\bar c$, the ideal
generated by $\Cot(\check E)_\xi$ lies in $(c)+\mathfrak m^2$.
\end{reading}

The chain counterexamples use the representatives fixed in
Proposition~\ref{prop:chain}; within that chain they hold for every
admissible covering and choice of cotangential generators.

\section{Two tools}\label{sec:tools}

The following valuative test is standard for integral closures; we
state it for $\wp$.

\begin{lemma}[valuative test]\label{lem:val}
Let $E=(J,b)$, let $\zeta\in Z$, and let $v\colon\cO_{Z,\zeta}\to
\mathbb R_{\ge0}\cup\{\infty\}$ satisfy $v(1)=0$, $v(gh)=v(g)+v(h)$ and
$v(g+h)\ge\min(v(g),v(h))$.  Put
\[
\mu_v=\min_{0\le j<b}\frac{v(\Diff^{(j)}J)}{b-j},\qquad
v(I)=\min_{h\in I}v(h).
\]
Then $v(h)\ge d\mu_v$ for every $d\ge0$ and every $h\in\wp(E,d)_\zeta$.
\end{lemma}

\begin{proof}
The degree-$e$ part $A_e$ of the algebra $A(E)$ of
Definition~\ref{def:wp}(b) is the $\cO$-span of products
$h_1\cdots h_k$ with $h_i\in\Diff^{(j_i)}J$ and $\sum(b-j_i)=e$, so
$v(A_e)\ge e\mu_v$.  Let $hT^d$ be integral over $A(E)$.  Comparing
the coefficients of $T^{sd}$ in an integral equation, we get
$h^s+\sum_{i=1}^s c_ih^{s-i}=0$ with $c_i\in A_{di}$.  If
$v(h)<d\mu_v$, then for $i\ge1$
$v(c_ih^{s-i})\ge di\mu_v+(s-i)v(h)>s\,v(h)=v(h^s)$, which is
impossible.  Integral closure commutes with localisation, so this
covers $\wp(E,d)_\zeta$.
\end{proof}

We apply Lemma~\ref{lem:val} to three kinds of $v$:
\begin{enumerate}[label=(\roman*),ref=\roman*]
\item the order $\ord_\eta$ at a point $\eta$;
\item a \emph{monomial valuation} on
  $\hat\cO_{Z,\zeta}=\kappa[[z_1,\dots,z_{\dim Z}]]$, where $\zeta$ is a
  closed point and $\kappa$ the algebraic closure of $K$ in the
  completion \Hc{Def.~3.3, p.~8},
  $v(\sum c_\alpha z^\alpha)=\min\{\langle w,\alpha\rangle:c_\alpha\ne0\}$
  for a weight vector $w>0$;
\item an \emph{arc} $v=\ord_s\circ\varphi$ for a local homomorphism
  $\varphi\colon\hat\cO\to\Kbar[[s]]$.
\end{enumerate}

\begin{lemma}\label{lem:sing}
For every ideal exponent $E$, every $d\ge0$ and every point
$\eta\in\Sing(E)$, every $h\in\wp(E,d)_\eta$ has $\ord_\eta h\ge d$.  If
$\Sigma\subset\Sing(E)$ is smooth, then $\wp(E,d)\subset I(\Sigma)^d$
near $\Sigma$.
\end{lemma}

\begin{proof}
Take $v=\ord_\eta$ in Lemma~\ref{lem:val}.  Since $\ord_\eta J\ge b$ and
operators of order $\le j$ lower orders by at most $j$, we get
$\mu_v\ge1$.  For smooth $\Sigma$, an element of order $\ge d$ at every
point of $\Sigma$ lies in $I(\Sigma)^d$, because locally $I(\Sigma)$ is
generated by part of a regular system of parameters.
\end{proof}

\section{The basic example}\label{sec:example}

Throughout this section $p$ is a prime, $K$ is perfect of characteristic
$p$, $Z=\mathbb A^2_K=\operatorname{Spec}K[x,y]$ and $\xi=0$.  For $n\ge1$
with $p\nmid n$ put
\[
f_n=x^p+y^n,\qquad E_n=(f_n,p).
\]
The main example of this paper is $E_n$ with $n>2p$.  Its smallest
instance is $E_5=(x^2+y^5,2)$ in characteristic $2$, which we carry
along as a worked example.  Note that $p\nmid n$ excludes $n=2p$.

For $j<p$ we have $\partial_x^{(i)}x^p=\binom pix^{p-i}=0$ when $0<i<p$,
and $\partial_x^{(p)}x^p=1$.  Hence for $j<p$
\begin{equation}\label{eq:diffEn}
\Diff^{(j)}(f_n)=\bigl(f_n,\ y^{n-i}:1\le i\le j,\ \tbinom ni\not\equiv0\bmod p\bigr),
\end{equation}
and $\binom n1=n\not\equiv0$.

\begin{proposition}\label{prop:geomEk}
Let $n>p$ with $p\nmid n$.
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:ek-sing} $\Sing(E_n)=\{0\}$ and $\hat E_n=E_n$.
\item\label{item:ek-blowup} Let $\pi$ be the blowup of $0$.  In the chart
  $x=x'y$ the transform is $(x'^p+y^{n-p},p)$, that is, $E_{n-p}$ at the
  origin $\xi'$ of the chart.  In the chart $y=y'x$ it is
  $(1+x^{n-p}y'^n,p)$, which has no singular point.  On the first chart
  no point other than $\xi'$ has order $\ge p$, and $\xi'$ is singular if
  and only if $n>2p$.
\item\label{item:ek-res} $E_n$ is resolved by $\lfloor n/p\rfloor$ successive
  blowups of the unique singular point.  The points blown up carry
  $E_n,E_{n-p},\dots,E_{n-(\lfloor n/p\rfloor-1)p}$, all with exponent $>p$.
  The exponent of the $y$-term drops by $p$ at each step, from $n$ to
  $n\bmod p$.  Equivalently, the order of the coefficient ideal
  (Proposition~\ref{prop:AREk}) drops by $p!$ at each step.
\end{enumerate}
\end{proposition}

This assertion is germwise at $0$.  In Definition~\ref{def:Y}, use these
representatives on a neighborhood of $0$; complementary opens have empty
singular locus for these exponents.

\begin{proof}
\eqref{item:ek-sing} At a point of order $\ge p$ the derivative
$\partial_yf_n=ny^{n-1}$ vanishes, so $y=0$ and then $x=0$.  The order is
at most $p$ everywhere, because $\partial_x^{(p)}f_n=1$.
\eqref{item:ek-blowup} We have $f_n(x'y,y)=y^p(x'^p+y^{n-p})$ and
$f_n(x,y'x)=x^p(1+x^{n-p}y'^n)$.  Away from the exceptional divisor $\pi$ is an isomorphism, so by
\eqref{item:ek-sing} there are no singular points there.  At a point
$(c,0)$ of the first chart with $c\ne0$, the transform takes the value
$c^p\ne0$.  At $\xi'$ the
order is $\min(p,n-p)$.
\eqref{item:ek-res} follows from \eqref{item:ek-blowup} by induction,
since $p\nmid n-jp$.
\end{proof}

\begin{example}\label{ex:E5geom}
For $p=2$ and $n=5$: $f_5(x'y,y)=y^2(x'^2+y^3)$, so the blowup of $0$
gives $E_3=(x'^2+y^3,2)$ at $\xi'$.  A second blowup gives $(x''^2+y,2)$,
which is resolved.  The exponent of the $y$-term goes $5\to3\to1$, in
$\lfloor5/2\rfloor=2$ blowups.
\end{example}

It is natural to expect, as in characteristic zero, that $\{x=0\}$ has
maximal contact with $E_n$.  By Proposition~\ref{prop:geomEk}, every
point of order $p$ of every transform under point blowups lies on the
strict transform of $\{x=0\}$.  So one expects $x\in\wp(E_n,1)$ and
$\Inv_0(E_n)=(2,1,1)$.  In fact $x\notin\wp(E_n,1)$.

\begin{proposition}\label{prop:invEk}
Let $n>p$ with $p\nmid n$.  The ideal $G$ generated by the edge algebra
of $E_n$ at $0$ is $(\xb^p)$, and $\Inv_0(E_n)=(2,1,p)$.  In particular,
for $1\le d<p$ no element of $\wp(E_n,d)$ has order $d$, and
$x\notin\wp(E_n,1)$.
\end{proposition}

\begin{proof}
\emph{Step 1: initial forms.}  Let $v$ be the monomial valuation with
$v(x)=n$ and $v(y)=p$.  By \eqref{eq:diffEn}, the generator $f_n$ in
degree $p$ gives the ratio $v(f_n)/p=n$.  A generator $y^{n-i}$ in
degree $p-j$ ($i\le j$) gives $p(n-i)/(p-j)\ge p(n-j)/(p-j)\ge n$,
because $n\ge p$.  So $\mu_v=n$, and by Lemma~\ref{lem:val} every
$h\in\wp(E_n,d)$ has $v(h)\ge dn$.  If $\ord h=d$, each monomial
$x^ay^{d-a}$ of $\inn h$ has $v$-value $dn-(n-p)(d-a)$, which is $<dn$
unless $a=d$.  Hence $\inn h=c\,\xb^d$.

\emph{Step 2: no element of order $d<p$.}  Let $N\gg n$ and let
$\varphi\colon K[[x,y]]\to K[[s]]$ be the arc $x\mapsto-s^n+s^N$,
$y\mapsto s^p$, with $w=\ord_s\circ\varphi$.  Then
$\varphi(f_n)=-s^{np}+s^{Np}+s^{np}=s^{Np}$.  The ratios of the
generators $y^{n-i}$ become $p(n-i)/(p-j)\ge p(n-1)/(p-1)$, with
equality for $i=j=1$, so $\mu_w=\min(N,\,p(n-1)/(p-1))$.  Suppose
$h\in\wp(E_n,d)$, $1\le d<p$, has order $d$.  By Step~1,
$\inn h=c\,x^d$ with $c\ne0$.  A monomial $x^ay^b$ has leading exponent
$na+pb$ in $\varphi$.  Since $p\nmid n$ and $d<p$, the value $nd$ is
attained only by $(a,b)=(d,0)$, so the coefficient of $s^{nd}$ in
$\varphi(h)$ is $\pm c$.  Hence $w(h)\le nd<d\,p(n-1)/(p-1)\le d\mu_w$,
where the middle inequality holds because $n>p$.  This contradicts
Lemma~\ref{lem:val}.

\emph{Step 3.}  By Steps~1--2, the degree-$d$ part of the edge algebra
lies in $K\xb^d$ and vanishes for $d<p$.  It contains $\xb^p=\inn f_n$.
Hence $G=(\xb^p)$, $r=1$ and $q_1=p$.
\end{proof}

\begin{example}\label{ex:E5inv}
For $E_5$ in characteristic $2$ the proof reads as follows.  The
generators are $f_5$ in degree $2$ and $\Diff^{(1)}(f_5)=(f_5,y^4)$ in
degree $1$.  The monomial valuation $v(x)=5$, $v(y)=2$ has $\mu_v=5$, so
initial forms of order-$d$ elements are $c\,\xb^d$.  The arc $x=s^5+s^N$,
$y=s^2$ has $\varphi(f_5)=s^{2N}$ and $\mu_w=8$.  An element $cx+h_2$ of
$\wp(E_5,1)$ would have $w\le5<8$.  So $G=(\xb^2)$ and
$\Inv_0(E_5)=(2,1,2)$.
\end{example}

\begin{remark}\label{rem:invEk}
In characteristic~$2$ a SageMath computation of integral closures
confirms Proposition~\ref{prop:invEk} for $n=3,5,7$ \cite{Checks}.  The
degree-$2$ Veronese subalgebra of $A(E_n)$ is the Rees algebra of
$I=(f_n,y^{2n-2})$, so $x\in\wp(E_n,1)$ if and only if $x^2\in\bar I$.
The integral closure is $(f_n,\,y^{2n-2},\,xy^{3(n-1)/2})$ for these $n$,
and it contains neither $x^2$ nor~$y^n$.  For $p>2$ we did not compute
integral closures; the proof above does not use them.  The numerical
inputs of the proof (the singular loci, the blowup charts, $\mu_v$ and
$\mu_w$) were checked in SageMath for $p=2,3,5,7$ and four values of $n$
each \cite{Checks}.  If the two definitions of $\wp$ agree, as
\Hc{p.~17} asserts, then $S(x,1)\not\supset S(E_n)$: some LSB over some
$Z[t]$ is permissible for $E_n$ but not for $(x,1)$.  We do not exhibit
one.  If so, the point blowups over $Z$ alone do not detect $\wp$.
\end{remark}

\begin{remark}[dependence on the algebraic description]\label{rem:disjunction}
Proposition~\ref{prop:invEk} uses the algebraic description of $\wp$,
which is H-Theorem~4.4, imported there from \cite{Hir03}.
Strictly, what is proved is a disjunction: either
$\Inv_0(E_n)=(2,1,p)$, or H-Theorem~4.4 fails for $E_n$.
The counterexamples of \S\S\ref{sec:nega}--\ref{sec:mainI} are proved
under the algebraic description.  Their essential input is that
$\Inv_0(E_n)$ is the same for all $n>p$ with $p\nmid n$
(Proposition~\ref{prop:invEk}).  Theorem~\ref{thm:1662}\eqref{item:1662-b}
also uses Proposition~\ref{prop:invEI}.  If $x$ lay in the geometrically
defined $\wp(E_n,1)$ for \emph{every} such $n$, then
$\Inv_0(E_n)=(2,1,1)$ for all $n$, and the comparison of
Theorem~\ref{thm:1662}\eqref{item:1662-a} would go through unchanged.  If
it held for some $n$ only, the invariant could change along the
resolution of $E_n$, and we make no claim in that case.  A witness LSB,
if one exists, might use the ``smooth (or only regular)'' centres that
\Hc{Def.~2.4, p.~6} allows over localisations of $Z[t]$ with imperfect
residue fields.
\end{remark}

\begin{proposition}\label{prop:invEI}
Let $n>p$ with $p\nmid n$, and let $I$ be an ideal with
$x\in I\subset(x,y^2)$.  Put $E_n^I=E_n\cap(I,1)=(f_n+I^p,p)$.  Then
$\Sing(E_n^I)=\{0\}$, $\widehat{E_n^I}=E_n^I$, $x\in\wp(E_n^I,1)$, the
ideal generated by the edge algebra at $0$ is $(\xb)$, and
$\Inv_0(E_n^I)=(2,1,1)$.
\end{proposition}

\begin{proof}
$\Sing(E_n^I)\subset\Sing(E_n)=\{0\}$ by
Proposition~\ref{prop:geomEk}\eqref{item:ek-sing}.  Since $I\subset\mathfrak m$
and $x^p\in J=f_n+I^p$, the ideal $J$ has order exactly $p$ at $0$.  So
$\Sing(E_n^I)=\{0\}$ and $\widehat{E_n^I}=E_n^I$.  Since $x^p\in J$,
$(xT)^p\in A(E_n^I)$, so $x\in\wp(E_n^I,1)$.  Let $v$ be the monomial
valuation with $v(x)=\lambda\ge n$ and $v(y)=1$; then $v(f_n)=n$.  Every
element of $I^p\subset(x,y^2)^p$ is a combination of the
$x^ay^{2(p-a)}$, and a derivative of order $j$ of such a term has
$v\ge2p-2j$, since $\lambda\ge2$.  By \eqref{eq:diffEn},
$\Diff^{(j)}(f_n)$ has $v\ge n-j$.  So for $0\le j<p$,
\[
\frac{v(\Diff^{(j)}J)}{p-j}\ge\min\Bigl(\frac{2p-2j}{p-j},\frac{n-j}{p-j}\Bigr)>1,
\]
because $n>p$, and hence $\mu_v>1$.  Let $g\in\wp(E_n^I,d)$ have order $d$.
By Lemma~\ref{lem:val}, $v(g)\ge d\mu_v>d=v(y^d)$, so $\inn g$ contains
no monomial $\yb^d$.  Every monomial of $\inn g$ is therefore divisible
by $\xb$.  Hence the edge algebra lies in $(\xb)$ and contains $\xb$.
\end{proof}

\begin{proposition}\label{prop:AREk}
Let $n>p$ with $p\nmid n$, let $Y=\{x=0\}\cong\mathbb A^1$, and put
$c_n=n(p-1)!$.
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:ar-red} The ambient reduction of $E_n$ to $Y$ is
  $F_n=((y^{c_n}),p!)$.
\item\label{item:ar-inv} $F_n$ is edge-trivial at $0$, so $\Inv_0(F_n)=(1,1)$.
  Its maximum base-hike $\hat F_n=(y^{c_n},c_n)$ has
  $\Inv_0(\hat F_n)=(1,0,1)$.
\item\label{item:ar-tr} The transform of $F_n$ under the blowup of $0\in Y$
  is $((y^{c_n-p!}),p!)$, which is $F_{n-p}$ when $n-p>p$.
\end{enumerate}
\end{proposition}

\begin{proof}
\eqref{item:ar-red} By \eqref{eq:diffEn}, $\Diff^{(j)}(f_n)$ restricts on $Y$
to $(y^{n-i_j})$, where $i_j\le j$ is the largest index with
$\binom n{i_j}\not\equiv0$.  So $J^\sharp|_Y$ is generated by $y^e$ with
$e=\min_j(n-i_j)\,p!/(p-j)$.  Since $(n-j)/(p-j)\ge n/p$, the minimum is
$n(p-1)!$, attained at $j=0$.
\eqref{item:ar-inv} Since $c_n>p!$, every generator $y^{c_n-i}$
($i\le j$) of $A(F_n)$ in degree $p!-j$ has ratio
$(c_n-i)/(p!-j)\ge(c_n-j)/(p!-j)>1$.  So $\mu_{\ord}>1$, and no element of
$\wp(F_n,d)$ has order $d$.  For $\hat F_n$, let $p^v\,\|\,c_n$.  The
element $\partial^{(c_n-p^v)}y^{c_n}=\binom{c_n}{c_n-p^v}y^{p^v}$ is
nonzero by Lucas's theorem and lies in degree $p^v$.  So $(yT)^{p^v}$
lies in the algebra, $y\in\wp(\hat F_n,1)$, and the ideal generated by
the edge algebra is $(\yb)$.
\eqref{item:ar-tr} $y^{c_n}=y^{p!}\cdot y^{c_n-p!}$, and
$c_n-p!=(n-p)(p-1)!$.
\end{proof}

\begin{example}\label{ex:E5AR}
For $p=2$: $J^\sharp=(f_n)+(f_n,y^{n-1})^2$ restricts on $Y$ to $(y^n)$,
so $F_n=((y^n),2)$, and the transform of $F_5$ is $F_3=((y^3),2)$.  On the
other hypersurface $Y^\flat=\{x+y^2=0\}$ (relevant in
Example~\ref{ex:chainE5}), the reduction of $E_5$ in the coordinate $y$
is $((y^4),2)$.  Indeed $f_5=y^4+y^5$ there, and $(f_5,y^4)^2$ restricts
into $(y^8)$.  This reduction is edge-trivial, since
$\Diff^{(1)}(y^4)=(y^4)$ gives $\mu_{\ord}=2$.  Its transform $((y^2),2)$
under the blowup of $0$ has $\Inv_0=(1,0,1)$, because $(yT)^2=y^2T^2$ lies
in its algebra.
\end{example}

\section{The negative-degree part is trivial}\label{sec:nega}

The preprint introduces $\tilde\wp$ as the first of its new tools
(\Hc{\S1, item~(1), p.~3}; \Hc{\S5}).  It is natural to expect that
$\wpn(E,-a)$ carries information about $E$.  In fact it is the unit
ideal.

\begin{theorem}\label{thm:nega}
Let $E$ satisfy \eqref{eq:37} at a closed point $\xi\in\Sing(E)$.  Then
$\wpn(E,-a)_\xi=\cO_\xi$ for every $a>0$, and
$\tilde\wp(E,0)_\xi=\cO_\xi$.
\end{theorem}

\begin{proof}[First proof (from Definition~\ref{def:nega})]
Let $a\ge0$ and choose $d\ge1$ with $dm\ge a$.  Then $g^d\in\wpp(E,dm)$
has order $dm$, so some monomial $z^\beta$ with $|\beta|=dm$ occurs in
$g^d$ with a coefficient $c\neq0$.  Then
$\partial^{(\beta)}(g^d)\equiv c\pmod{\mathfrak m}$ is a unit.  Since
$\Diff^{(dm+a)}$ consists of the operators of order $\le dm+a$, it
contains $\partial^{(\beta)}$.  Hence the summand
$\Diff^{(dm+a)}\wpp(E,dm)$ of $\tilde\wp(E,-a)$ contains a unit.
\end{proof}

\begin{proof}[Second proof (from Theorems 4.5 and 6.3 of \cite{Hir17})]
Take $f=1$ and $q=m$ in the criterion of \Hc{Thm.~6.3}, with $g$ as
in (37).  We have $g^{p^\ell}\in\wp(E,mp^\ell)$, which lies in
$\wp(E,mp^\ell-a)$ by \eqref{eq:45}.  Hence $1\in\wpn(E,-a)_\xi$.
\end{proof}

\begin{remark}\label{rem:nega-in-text}
The key step appears in the preprint itself.  The proof of
\Hc{Lem.~5.6, p.~27} uses ``$\Diff^{(md'-md)}g^{d'-d}=\cO_{Z,\xi}$ by the
assumption on $g$''.  The proof of \Hc{Lem.~7.10, pp.~37--38} constructs an
operator $\partial=u^{-1}\delta\in\Diff^{(m)}$ with $\partial(g)=1$.  The
characteristic of $K$ plays no role in Theorem~\ref{thm:nega}.
\end{remark}

The preprint calls H-Theorem~9.2 ``the master key to the conceptual
development and applications of LLUED'' \Hc{p.~47}.  It is natural to
expect it to be the technical heart of the argument.  In fact it is
vacuous.

\begin{corollary}\label{cor:masterkey}
Let $g=y^q+\varepsilon$ be an LL-head of $\check E$ at $\xi$, where
$\check E$ satisfies \eqref{eq:37}.  Then $h=\varepsilon$ satisfies the
conclusion of \Hc{Thm.~9.2, p.~47}: $h\in\wpn(\check E)_\xi$,
$\ord h\ge\ord\varepsilon$, and $(g-h)^{1/p}\in\cO_\xi$.
If $D$ is permissible for $(g,q)$ and $y\in I(D)$, then $h=\varepsilon$
also satisfies the conclusion of \Hc{Thm.~9.3}.
\end{corollary}

\begin{proof}
$\varepsilon\in\cO_\xi=\wpn(\check E,-a)_\xi$ by Theorem~\ref{thm:nega},
and $g-\varepsilon=(y^{q/p})^p$.  H-Theorem~9.3 asks for
$h\in\wpn((g,q))$.  The ideal exponent $(g,q)$ satisfies (37) at $\xi$,
since $\ord g=q$, so $\wpn((g,q))_\xi=\cO_\xi$ by Theorem~\ref{thm:nega}.
Finally, permissibility gives $\ord_Dg\ge q$, and $y\in I(D)$ gives
$\ord_Dy^q\ge q$.  Therefore $\ord_D\varepsilon=\ord_D(g-y^q)\ge q$.
\end{proof}

The hypothesis $y\in I(D)$ can always be arranged, by \Hc{Lem.~7.3}.

The preprint asserts that elements of $\wpn(E,-a)$ transform by
``adding $a$-times the exceptional divisor'' \Hc{Rem.~7.7, p.~36}.  It
is natural to expect the resulting rule, Eq.~(59), to hold.  In fact it
fails for $E_n$ whenever $n>2p$.

\begin{theorem}\label{thm:59}
\Hc{Thm.~7.8, Eq.~(59), p.~37} is false.  Let $n>2p$ with $p\nmid n$, let
$E=E_n$, $\xi=0$, let $\pi$ be the blowup of $D=\{0\}$, let $\xi'$ be the
origin of the chart $x=x'y$, and let $a\ge1$.  The hypotheses of
H-Theorem~7.8 hold: $E$ satisfies (37) on $\Sing(E)$,
$\xi'\in\pi^{-1}(\xi)\cap\Sing(E')$, and $\Inv_{\xi'}(E')=\Inv_\xi(E)$.  But
\[
\wpn(E',-a)_{\xi'}=\cO_{\xi'}\ne(y^a)=I(D)^a\,\wpn(E,-a)\,\cO_{Z',\xi'}.
\]
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:geomEk}, $E$ and $E'=E_{n-p}$ (at $\xi'$) are
maximum base-hiked, with $\Sing(E)=\{0\}$ and $\Sing(E')=\{\xi'\}$.  So
they satisfy (37) at every point of their singular loci, with $g$ and
$g'$ suitable powers of $f_n$ and $f_{n-p}$.  Since $n>p$ and $n-p>p$,
Proposition~\ref{prop:invEk} gives $\Inv_\xi(E)=(2,1,p)=\Inv_{\xi'}(E')$.
By Theorem~\ref{thm:nega} the left side is $\cO_{\xi'}$ and
$\wpn(E,-a)=\cO$, so the right side is $I(D)^a\cO_{\xi'}=(y^a)$.
\end{proof}

For $E_5$ in characteristic $2$ this reads
$\wpn(E_3,-a)_{\xi'}=\cO\ne(y^a)$.

\begin{remark}\label{rem:60}
The derivation in \Hc{Rem.~7.9, Eq.~(60), p.~37} fails at the step
labelled ``degree down by division''.  That step uses
$\wpp(E',mp^\ell-a)_{\xi'}=(g')^{p^\ell}\wpn(E',-a)_{\xi'}$.  H-Theorem~6.3
gives only one inclusion, and here the right side is
$(g')^{p^\ell}\cO$, which is strictly smaller.  Take $E'=E_{n'}$ with
$n'=n-p>p$, and any admissible $m$ with $g'$ as in (37).  By
\eqref{eq:diffEn}, $y^{n'-1}\in\Diff^{(1)}(f_{n'})\subset\wp(E',p-1)$.  For
$N(p-1)\ge mp^\ell$ we get
$y^{N(n'-1)}\in\wp(E',N(p-1))\subset\wpp(E',mp^\ell-a)$ by \eqref{eq:45}.
But $y^{N(n'-1)}\in(g')^{p^\ell}\cO$ would force $g'=uy^m$ with $u$ a
unit.  Then $\yb^m$ would lie in the edge algebra, which contradicts
Proposition~\ref{prop:invEk}.  For $E_3$ in characteristic $2$ the
element is $y^2\in\wp(E_3,1)$.
\end{remark}

\begin{remark}[the domino fall]\label{rem:domino}
The ``domino fall'' \Hc{Lem.~16.8(1), p.~85} argues that
$g'(e-1)=g'(e)^p+h'(e-1)$ does not vanish at $\xi'$ when $g'(e)$ does
not, ``because $h'(e-1)$ vanishes there by the rule of transformation
of $\wpn$''.  Let $z$ generate the exceptional ideal at $\xi'$.  The
identity $g(e-1)=g(e)^p+h(e-1)$ in $\cO$ pulls back to an identity in
$\cO_{Z',\xi'}$ only if all three terms are divided by the same power
of $z$.  With $g'(e-1)=z^{-p}\pi^*g(e-1)$ and $g'(e)=z^{-1}\pi^*g(e)$,
this forces $h'(e-1)=z^{-p}\pi^*h(e-1)$.  That element vanishes on the
exceptional divisor only if $\ord_Dh(e-1)>p$, whereas
\Hc{Lem.~16.7, p.~85} provides only $\ord_Dh(e-1)\ge p$.  The rule
invoked, Eq.~(59), is false (Theorem~\ref{thm:59}), and membership in
$\wpn$ imposes no condition at all (Theorem~\ref{thm:nega}).  The
lemma is therefore unsupported.  Theorem~\ref{thm:1664} shows that its
intended consequence fails.
\end{remark}

\section{Core focusing}\label{sec:focus}

The preprint offers (43) and (44) as two definitions of the same
$\check E$ \Hc{p.~30}.  It is natural to expect them to agree, and to
expect each to ``focus'' $\hat E$ onto its Inv-max stratum while keeping
the information in $\hat E$.  In fact (44) does not focus at all, and
(43) keeps no information about $\hat E$.

\begin{proposition}\label{prop:44}
For every $\hat E$, the right side of (44) equals $S(\hat E)$.  Hence
(44) gives $\check E\sim\hat E$ and $\Sing(\check E)=\Sing(\hat E)$.
\end{proposition}

\begin{proof}
We use the geometric definition, in which (44) is phrased.  If
$S(I_1,q)$ and $S(I_2,q)$ both contain $S(\hat E)$, then so does
$S(I_1+I_2,q)=S(I_1,q)\cap S(I_2,q)$ \Hc{p.~24}.  So the ideals $I$
with $S(I,q)\supset S(\hat E)$ form a directed family, and their union
$\wp(\hat E,q)$ is one of them, because the family is directed and
$\cO_Z$ is noetherian.  Hence $S(\wp(\hat E,q_i),q_i)\supset S(\hat E)$
for each $i$, and the intersection in (44) is $S(\hat E)$.
\end{proof}

\begin{proposition}\label{prop:43}
Suppose the Inv-max stratum $\Sigma$ of $\hat E$ is smooth (and
closed).  Then the maximum in (43) exists and equals
$\wp((I(\Sigma),1))=\bigoplus_dI(\Sigma)^dT^d$.  Hence (43) gives
$\check E\sim(I(\Sigma),1)$, and
$\Inv_\xi(\check E)=(\dim Z,\,\dim Z-c,\,1,\dots,1)$ at every $\xi\in\Sigma$,
where $c=\operatorname{codim}\Sigma$ and $1$ is repeated $c$ times.
\end{proposition}

\begin{proof}
$(I(\Sigma),1)$ has singular locus $\Sigma$.  Its algebra $A$ is the
Rees algebra of $I(\Sigma)$, which is integrally closed because
$I(\Sigma)$ is locally generated by part of a regular system of
parameters.  So $\wp((I(\Sigma),1))=\bigoplus_dI(\Sigma)^dT^d$.  If $E$
is any ideal exponent with $\Sing(E)=\Sigma$, then
$\wp(E)\subset\bigoplus_dI(\Sigma)^dT^d$ by Lemma~\ref{lem:sing}.  The
same lemma, applied to $\hat E$ with $\Sigma\subset\Sing(\hat E)$, gives
$\wp(\hat E)\subset\bigoplus_dI(\Sigma)^dT^d$.  So
$\wp((I(\Sigma),1))$ is the largest $\wp$ allowed by (43), and it is
attained.  By \eqref{eq:35}, $\check E\sim(I(\Sigma),1)$.  At
$\xi\in\Sigma$ the edge algebra is generated by the linear forms
$\bar z_1,\dots,\bar z_c$ of a regular system of parameters with
$I(\Sigma)=(z_1,\dots,z_c)$.
\end{proof}

\begin{remark}\label{rem:43repair}
For $E=E_n$ with $n>2p$ (\S\ref{sec:example}), $\Sigma=\{0\}$, and (43)
gives $\check E\sim((x,y),1)$.  This is resolved by one blowup, while
$E_n$ is not; for instance $E_5$ in characteristic~$2$.  A natural repair
is $\check E:=\hat E\cap(I(\Sigma),1)$ for smooth $\Sigma$.  It has singular locus $\Sigma$ and
$\wp\supset\wp((I(\Sigma),1))$, so by the proof of
Proposition~\ref{prop:43} it is equivalent to $(I(\Sigma),1)$ as well.
\end{remark}

We now turn to an example of the type studied by Narasimhan
\cite{Nar83a,Nar83b}.  Every property of it that we use is checked
below.

\begin{example}\label{ex:nar}
Let $p=2$, $Z=\mathbb A^4$ with coordinates $(x,y,z,w)$,
$f=x^2+yz^3+zw^3+y^7w$, $E=(f,2)$, and let $C$ be the monomial curve
$t\mapsto(t^{32},t^7,t^{19},t^{15})$.  Then:
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:nar-sing} $C\subset\Sing(E)$ and $\hat E=E$;
\item\label{item:nar-emb} the embedding dimension of $C$ at $0$ is $4$, so
  no smooth hypersurface germ at $0$ contains $C$;
\item\label{item:nar-eq} $\Sing(E)=C$ as sets.
\end{enumerate}
\end{example}

\begin{proof}
\eqref{item:nar-sing} Along $C$ the four terms of $f$ all equal $t^{64}$.
The derivatives are $f_x=0$, $f_y=z^3+y^6w$, $f_z=yz^2+w^3$ and
$f_w=zw^2+y^7$.  Along $C$ the two terms of each derivative are equal
($t^{57}$, $t^{45}$ and $t^{49}$ respectively), so the derivatives
vanish on $C$.  Since $\partial_x^{(2)}f=1$, $\ord f\le2$ everywhere,
so $\hat E=E$.
\eqref{item:nar-emb} The coordinate ring of $C$ is the semigroup ring of
$\langle 7,15,19,32\rangle$.  None of $7,15,19,32$ is a sum of the
others: $15$ is not a multiple of $7$; $19-15$ and $19-7a$ are not in
$\langle7\rangle$; and $32$ minus any element of
$\langle7,15,19\rangle$ below $32$ is again outside
$\langle7,15,19\rangle$.  So the maximal ideal of $\cO_{C,0}$ needs four
generators.
\eqref{item:nar-eq} is a computation: the radical of
$(f,f_x,f_y,f_z,f_w)$ is $I(C)$ \cite[V2]{Dump}.  It is used only in
Remark~\ref{rem:narasimhan-10}.
\end{proof}

The preprint asserts \Hc{Thm.~6.1, p.~29} that ``for every $d>0$ and
every $\xi\in\Sing(\hat E)_{cl}$ we have $d=\ord_\xi\wp(\hat E,d)$
provided $\wp(\hat E,d)\ne(0)$''.  It is natural to expect this, since
$\hat E$ has an element of degree equal to its order.  In fact it fails
for $d=1$.

\begin{proposition}\label{prop:thm61}
In Example~\ref{ex:nar}, $\wp(\hat E,1)\ni f_y\ne0$, but every element
of $\wp(\hat E,1)_0$ has order $\ge2$ at $0$.  So
\Hc{Thm.~6.1, second sentence} is false.
\end{proposition}

\begin{proof}
$f_y\in\Diff^{(1)}(f)\subset\wp(E,1)$.  Let $h\in\wp(E,1)_0$.  By
Lemma~\ref{lem:sing}, $h$ vanishes on $\Sing(E)\supset C$.  If
$\ord_0h=1$, then near $0$ the curve $C$ lies in the smooth
hypersurface $\{h=0\}$, which contradicts
Example~\ref{ex:nar}\eqref{item:nar-emb}.
\end{proof}

The restriction of H-Theorem~6.1 to $d$ divisible by the hike degree is
what Definition~\ref{def:nega} uses, and that restricted form holds for
the element of (37).

\begin{proposition}\label{prop:narInv}
In Example~\ref{ex:nar}, $\Inv_\eta(\hat E)\ne\Inv_0(\hat E)$ for every
closed point $\eta\in C\setminus\{0\}$.  Hence $\Sigma\ne\Sing(\hat E)$,
and the singular-locus prescriptions in (43) and (44) differ wherever
(43) defines an ideal exponent.
\end{proposition}

\begin{proof}
Let $\eta$ be the image of $t_0\in\Kbar^\times$.  Then
$f_z\in\wp(E,1)$ vanishes at $\eta$, and
$\partial_y(f_z)=z^2$ takes the value $t_0^{38}\neq0$ there, so
$\ord_\eta f_z=1$.  So the edge algebra at $\eta$ has a nonzero element
of degree $1$, and the generators of $G$ at $\eta$ include one of
degree $q=1$.  At $0$ the edge algebra contains $\xb^2=\inn_0f$, so
$r(0)\ge1$, and it has no element of degree $1$
(Proposition~\ref{prop:thm61}), so all $q_j(0)\ge2$.  The two
invariants differ in the entry $\dim Z-r$ if $r(0)\ne r(\eta)$, and
otherwise in the $q$-entries.  So $\Inv$ is not constant on
$C\subset\Sing(\hat E)$, the stratum $\Sigma$ is a proper subset of
$\Sing(\hat E)$.  Where (43) defines an ideal exponent, it prescribes
$\Sing(\check E)=\Sigma$; (44) gives
$\Sing(\check E)=\Sing(\hat E)$ (Proposition~\ref{prop:44}).
\end{proof}

\S10 of \cite{Hir17} asserts that $\Sing(\check E)$ lies in every tail
hypersurface \Hc{Thms.~10.3--10.4, p.~60}, and the construction there
uses ``the constancy of $\Inv_\eta(\check E)$ throughout
$\Sing(\check E)$'' \Hc{p.~60; Def.~10.2}.  It is natural to expect
core focusing to guarantee both.  Under reading~(44) it guarantees
neither.

\begin{proposition}\label{prop:nar44}
In Example~\ref{ex:nar}, read $\check E$ by (44).  Then:
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:n44-a} $\Sing(\check E)\supset C$, and $\Inv_\eta(\check E)$ is
  not constant on $\Sing(\check E)$;
\item\label{item:n44-b} no smooth hypersurface germ at $0$ contains
  $\Sing(\check E)$, so the conclusion of \Hc{Thm.~10.4} fails for every
  LL-chain of $\check E$ at $0$;
\item\label{item:n44-c} \Hc{Cor.~9.19, p.~56} and \Hc{Thm.~10.4} cannot both
  hold at $0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\eqref{item:n44-a} By Proposition~\ref{prop:44}, $\check E\sim\hat E$.  So
$\Sing(\check E)=\Sing(\hat E)\supset C$ and, by \eqref{eq:35},
$\wp(\check E)=\wp(\hat E)$.  The second claim is
Proposition~\ref{prop:narInv}.
\eqref{item:n44-b} The first claim is
Example~\ref{ex:nar}\eqref{item:nar-emb}.  The tail $g(e)$ of an LL-chain
at $0$ has order $1$, so the tail hypersurface is smooth at $0$ and
cannot contain $C$.
\eqref{item:n44-c} Since $\xb^2=\inn_0f$ lies in the edge algebra at $0$,
Reading~\ref{read:cot} gives $\xb\in v(\check E)_0\ne0$.
H-Cor.~9.19 asserts that $v(\check E)_0$ is generated by the images of
tails of LL-chains at $0$, so at least one such chain would exist, and
by \eqref{item:n44-b} it violates H-Thm.~10.4.
\end{proof}

\begin{remark}\label{rem:narasimhan-10}
Under reading~(43), Example~\ref{ex:nar} does not refute H-\S10 directly.
By Proposition~\ref{prop:narInv}, $\Sigma$ is a proper subset of
$\Sing(\hat E)$, which equals $C$ by
Example~\ref{ex:nar}\eqref{item:nar-eq} (a computation).  So if $\Sigma$ is
closed, as (43) requires, it is finite, and every finite set of points
lies locally in a smooth hypersurface.  One may expect that $\Inv_0(\hat E)=(4,3,2)$ and
$\Sigma=\{0\}$; we have not verified this.  Refining the top locus by
edge data is the device that Hauser names as the way around
Narasimhan's example \cite[p.~7]{Hau08}.
\end{remark}

Example~\ref{ex:nar} and Propositions~\ref{prop:thm61}, \ref{prop:narInv}
and~\ref{prop:nar44} are proved only in characteristic~$2$.  The
general statements they rest on, Lemma~\ref{lem:sing} and
Propositions~\ref{prop:44} and~\ref{prop:43}, hold in every
characteristic.

\begin{question}\label{q:narp}
For $p>2$, is there a maximum base-hiked ideal exponent $\hat E$ with
$\wp(\hat E,1)\ne0$ whose singular locus contains a curve lying in no
smooth hypersurface germ at a point $\xi$ where $v(\hat E)_\xi\ne0$?
\end{question}

For such an $\hat E$ the arguments of Propositions~\ref{prop:thm61}
and~\ref{prop:nar44} would refute H-Thm.~6.1 (second sentence) and, under
reading~(44), H-Thm.~10.4 in characteristic~$p$.  We have not checked any
such example.  Narasimhan's paper \cite{Nar83a}, which we have not
opened, concerns, by its title, equimultiple curves in positive
characteristic and may already provide one.

\section{The ambient-reduction chain of \texorpdfstring{$E_n$}{En}}\label{sec:chain}

We compute the chain of Definition~\ref{def:Y} for $E=E_n$, $n>p$,
$p\nmid n$, under Readings~\ref{read:cot}, \ref{read:check}
and~\ref{read:Cot}.  We use the coordinates $(x,y)$ of
\S\ref{sec:example}; the preprint's edge parameter, called $y$ there, is
our $x$.

\begin{proposition}\label{prop:chain}
Let $n>p$ with $p\nmid n$ and $E(0)=E_n$.  Work near the origin, let
$I_s$ be the ideal generated by $\Cot(\check E(s))$, and choose the
representatives recursively by $A_0=(0)$,
$A_{s+1}=A_s+I_s$, $E(s+1)=E_n^{A_{s+1}}$, and
$\check E(s)=\hat E(s)=E(s)$.  These are admissible under reading~(44).
For every admissible choice of covering and cotangential generators
with these representatives:
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:ch-tail} $\check E(0)=E_n$.  The LL-chain $f_n=x^p+h(0)$
  with $h(0)=y^n$ is produced by the case analysis of \Hc{\S9.7}, and its
  tail is $x$.  Hence $x\in I_0\subset(x,y^2)$, and $E(1)\sim E_n^{I_0}$;
\item\label{item:ch-E1} For $s\ge1$, put $A_s=I_0+\cdots+I_{s-1}$.
  Then $E(s)=(f_n+A_s^p,p)$, $x\in A_s\subset(x,y^2)$,
  $\Inv_0(\check E(s))=(2,1,1)$, and $I_s\subset(x,y^2)$;
\item\label{item:ch-Y} $\Sing\cY(s)=\{0\}$ for every $s\ge0$.  The
  singular loci therefore stabilise from $s=0$, and the terminal plat
  is $\nabla=\{0\}$ under the first-stabilisation convention;
\item\label{item:ch-dim} $\operatorname{rank}v(\check E(s))=1$ and
  $\dim\cY(s)=1$ for every $s\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\eqref{item:ch-tail} We have $\Sing(E_n)=\{0\}$ and
$\ord_0(f_n)=p$, so $\hat E(0)=E_n$ and (44) permits the chosen
representative $\check E(0)=E_n$.  The head is $x^p+\varepsilon$ with
$\varepsilon=y^n$ and $q=p$, so
$e=1$.  In the decomposition $y^n=y^{\alpha+p\beta+q\gamma_0}$ of
\Hc{\S9.3--9.4}, we have $0\le\alpha<p$ and $0\le\beta<p^{e-1}=1$, so
$\beta=0$; the unit coefficient $u_0$ is $1$.  Thus $n=\alpha+p\gamma_0$
with $0<\alpha<p$.
\begin{itemize}
\item If $n>2p$, then $\gamma_0\ge2$ and $|p\gamma_0|\ge2p$.  This is
  case~(I) of \Hc{Lem.~9.6, Rem.~9.9}, and
  $H^\flat(y^n)=\partial^{(\alpha)}(y^n)\,\partial^{(p\gamma_0)}(y^n)
  =\binom n\alpha\binom n{p\gamma_0}y^n=y^n$ by Lucas's theorem.
\item If $p<n<2p$, then $\gamma_0=1$, which is case~(III) of
  \Hc{Lem.~9.6, Rem.~9.11}.  There $h^\flat(y^n)=\binom n\alpha\binom np\,y^n=y^n$ by
  Lucas's theorem, since the base-$p$ digits of $n$ are $(1,\alpha)$.
  This is a fixed point, so $H^\flat(y^n)=y^n$.
\end{itemize}
In both cases $g(1)=(f_n-y^n)^{1/p}=x$.  By Reading~\ref{read:Cot},
$x\in I_0\subset(x)+\mathfrak m^2=(x,y^2)$, because
$v(\check E(0))=K\xb$ (Proposition~\ref{prop:invEk} and
Reading~\ref{read:cot}).  Then Definition~\ref{def:cap} gives
$E(1)\sim(f_n+I_0^p,p)=E_n^{I_0}$.
\eqref{item:ch-E1} Put $A_0=(0)$ and
$A_s=I_0+\cdots+I_{s-1}$ for $s\ge1$.  The first part gives
$x\in A_1\subset(x,y^2)$ and
$E(1)=(f_n+A_1^p,p)$.  Suppose inductively that
$E(s)=(f_n+A_s^p,p)$ and $x\in A_s\subset(x,y^2)$.
Proposition~\ref{prop:invEI} gives $\Sing E(s)=\{0\}$,
$\hat E(s)=E(s)$, $\Inv_0(E(s))=(2,1,1)$, and
$v(E(s))_0=K\xb$.  Thus (44) permits our choice
$\check E(s)=E(s)$, and Reading~\ref{read:Cot} gives
$I_s\subset(x,y^2)$.  Hence $x\in A_{s+1}=A_s+I_s\subset(x,y^2)$.
By Definition~\ref{def:cap}, the defining relation for the chain is
$S(E(s+1))=S(E(s))\cap S(I_s,1)$.  The chosen representative satisfies
this relation, since
$S(E_n^{A_{s+1}})=S(E_n)\cap S(A_s+I_s,1)$ and
$S(A_s+I_s,1)=S(A_s,1)\cap S(I_s,1)$.
Thus $E(s+1)=E_n^{A_{s+1}}=(f_n+A_{s+1}^p,p)$ is admissible, closing
the induction.
\eqref{item:ch-Y} For $s=0$, Proposition~\ref{prop:geomEk} gives
$\Sing E(0)=\{0\}$; for $s\ge1$ this is the induction above.
Every reduction $F_j(Y_{ji})$ has singular locus contained in
$\Sing E(s)\cap Y_{ji}$ by \Hc{Thm.~3.10, p.~10}.  Conversely, the
generators of $E(s)$ have order at least $p$ at $0$, and all $Y_{ji}$
pass through $0$.  In the formula for ambient reduction
(Definition~\ref{def:AR}), each derivative of order $j$ has order at
least $p-j$, so its contribution to $J^\sharp|_{Y_{ji}}$ has order at
least $p!$.  Thus $0$ is singular for every reduction, giving
$\Sing\cY(s)=\{0\}$.
\eqref{item:ch-dim} Proposition~\ref{prop:invEk} gives
$v(\check E(0))=K\xb$.  The induction and
Proposition~\ref{prop:invEI} give the same for all $s\ge1$.
Definition~\ref{def:Y} therefore gives $\dim\cY(s)=2-1=1$ for every $s$.
\end{proof}

\begin{example}\label{ex:chainE5}
For $E_5$ in characteristic $2$ the ideal $I_0$ can be computed exactly.
With the edge parameter $X=x+y^2$ the head is $X^2+\varepsilon$ with
$\varepsilon=y^4+y^5$.  This has no $X$-terms, so it is its own
$g$-cleaning \Hc{Def.~7.18, Eq.~(64), p.~41}.  Its top monomial $y^5$ is
in case~(I) of \Hc{Lem.~9.6}, and
$H^\flat(\varepsilon)=\partial_y(\varepsilon)\,\partial_y^{(4)}(\varepsilon)
=y^4(1+y)=\varepsilon$.  So $X=x+y^2$ is a second tail.  Hence
$I_0=(x,y^2)$, and
\[
E(1)\sim E_5^\natural=E_5\cap((x,y^2),1)=((x^2,xy^2,y^4),2).
\]
\end{example}

The preprint asserts that once the singular loci stabilise,
$\Sing\cY(s)=\Sing\cY(s+1)$, the chain produces a smooth centre
$\{f=0\}$ defined by cotangent generators, and that the dimensions of
the $\cY(s)$ strictly decrease \Hc{Thm.~15.9, p.~79; Thm.~15.10, Step~2,
p.~80}.  It is natural to expect stabilisation to force this.  In fact
it does not.

\begin{theorem}\label{thm:1510}
Let $n>p$ with $p\nmid n$ and use the admissible chain of
Proposition~\ref{prop:chain}, with any covering and cotangential
generators permitted there.
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:1510-a} The claims of \Hc{Thm.~15.10, Step~2} for $s=0$ are
  false for every cotangential generator $c$ of order $1$.  First,
  $S((c),1)\ne S(\check E(0))\cap S(\Cot,1)=S(E(1))$.  Second, no ideal $J'$
  with $(J',p)\sim\check E(0)$ lies in $(c)^p$.  Third,
  $\Sing(\check E(1))=\{0\}\ne\{c=0\}$.
\item\label{item:1510-b} The singular loci stabilise already at
  $s=0$, but $\dim\cY(0)=\dim\cY(1)=1$.  Thus the strict dimension drop
  of \Hc{Thm.~15.10(2)} under the first-stabilisation convention, and
  the chain $\dim Z>\dim\cY(0)>\dim\cY(1)$ of \Hc{Thm.~15.9}, fail.
\end{enumerate}
\end{theorem}

\begin{proof}
\eqref{item:1510-a} The blowup of the smooth curve $\{c=0\}$ is
permissible for $((c),1)$.  It is not permissible for $E(1)$, whose
singular locus is $\{0\}$.
If $J'\subset(c)^p$, then $\Sing(J',p)\supset\{c=0\}$, whereas
$\Sing\check E(0)=\{0\}$.  The third
claim is Proposition~\ref{prop:chain}\eqref{item:ch-E1}.
\eqref{item:1510-b} By Proposition~\ref{prop:chain}\eqref{item:ch-Y}
and~\eqref{item:ch-dim}, the singular loci stabilise at $s=0$ while
$\dim\cY(0)=\dim\cY(1)=1$.
\end{proof}

\begin{remark}\label{rem:1510}
Here $\nabla=\{0\}$ happens to be smooth, so the conclusion of
\Hc{Thm.~15.10(3)} holds in this example although its proof fails.
Whether $\nabla$ is always smooth is open (Question~\ref{q:plat}).
\Hc{Thm.~15.9} also asserts that ``$Y(t+1)$ is smooth, i.e.\ for all
$i$, $F(t+1)_j$ is the zero ideal''.  By \Hc{Def.~15.11} this means
$\Sing\cY(t+1)=\emptyset$.  That contradicts \Hc{Thm.~15.10(3)} in
general, and it fails here, where $\Sing\cY(1)=\{0\}$.
\end{remark}

\section{Main Theorem I}\label{sec:mainI}

Throughout this section let $n>2p$ with $p\nmid n$, and let $E=E_n$
with the admissible chain of Proposition~\ref{prop:chain}, so that
$\nabla=\{0\}$
(Proposition~\ref{prop:chain}\eqref{item:ch-Y}).  Take $D=\nabla$.  The
blowup $\pi$ of $0$ is permissible, $\nabla'=\emptyset$, and
$D'=\emptyset$.  So every point $\xi'\in\pi^{-1}(0)$ is a point of
$\pi^{-1}(D)\setminus D'$, as in \Hc{Thm.~16.6(2)}, and of
$\pi^{-1}(\nabla)\setminus\nabla'$, as in \Hc{Thm.~16.6(4), Cor.~16.9}.
Let $\xi'$ be the origin of the chart $x=x'y$.  By
Proposition~\ref{prop:geomEk}, the transform at $\xi'$ is $E_{n-p}$,
and it is singular there.

\begin{reading}[the invariant of an AR-scheme]\label{read:invY}
Main Theorem~I compares strings
\[
(\Inv_\xi(\cY(0)),\Inv_\xi(\cY(1)),\dots,\Inv_\xi(\cY(m-1))).
\]
Here $\cY(m-1)$ is the terminal level, as in \Hc{Cor.~16.9} and the
proof of H-Thm.~16.6 (p.~86), so $m-1=t$.  But $\Inv_\xi(\cY(i))$ is not
defined in \cite{Hir17}.  We consider four readings:
\begin{enumerate}[label=(\Roman*),ref=\Roman*]
\item\label{item:rd-1} $\Inv_\xi(\check E(i))$;
\item\label{item:rd-2} $\Inv_\xi(\hat E(i))$;
\item\label{item:rd-3} $\Inv_\xi$ of the reduced members $F_j(Y_{ji})$ on $Y_{ji}$;
\item\label{item:rd-4} $\Inv_\xi$ of their maximum base-hikes.
\end{enumerate}
At $\xi'$ the members $\cY'(i)$ may be either the transforms of the
members of $\cY(i)$ or the members of the chain computed afresh from the
transform $E'$.  The preprint uses both: \Hc{Thm.~16.6} speaks of
transforms, and \Hc{\S16.3, p.~87} says that ``core-edge focusing is
renewed \dots\ after each sequence of blowups''.
\end{reading}

It is natural to expect that once the whole terminal plat is blown up,
the transforms have no singular point over it, as
\Hc{Thm.~16.6(4), Cor.~16.9} assert.  In fact they do.

\begin{theorem}\label{thm:1664}
Under Reading~\ref{read:check}:
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:1664-a} \Hc{Thm.~16.6(4), p.~84} is false: the member
  $\check E(0)=E_n$ of $\cY(0)$ has transform $E_{n-p}$, which is singular
  at $\xi'$;
\item\label{item:1664-b} in readings~\eqref{item:rd-1} and~\eqref{item:rd-2}
  of Reading~\ref{read:invY}, the conclusion of \Hc{Cor.~16.9, p.~85} is
  false at $\xi'$.
\end{enumerate}
\end{theorem}

\begin{proof}
\eqref{item:1664-a} This is Proposition~\ref{prop:geomEk}\eqref{item:ek-blowup}.
\eqref{item:1664-b} The conclusion of H-Cor.~16.9 is a strict drop of
$\Inv(\cY(m-1))$ at $\xi'$.  It fails by
Theorem~\ref{thm:1662}\eqref{item:1662-a}.
\end{proof}

The proof of H-Cor.~16.9 fails in every reading.  It asserts that $g(0)'$
does not vanish at $\xi'\in\pi^{-1}(\nabla)\setminus\nabla'$.  But the
transform of $g(0)=f_n$ is $y^{-p}\pi^*f_n=x'^p+y^{n-p}$, which vanishes
at $\xi'$.  The identification ``$\nabla=\{g(e)=0\}$'' of \Hc{Eq.~(129),
p.~84} also fails for every tail $g(e)$: a tail has order $1$, so
$\{g(e)=0\}$ is a curve, while $\nabla=\{0\}$.  Part~\eqref{item:1664-a}
does not depend on the covering or cotangential generators within this
chosen chain.

It is natural to expect that blowing up $\nabla$ strictly lowers the
string at the points of $\pi^{-1}(D)\setminus D'$, as \Hc{Thm.~16.6(2)}
asserts, so that the induction of \Hc{Thm.~16.13} terminates.  In fact
the string does not change.

\begin{theorem}\label{thm:1662}
Under Reading~\ref{read:check}, in readings~\eqref{item:rd-1}
and~\eqref{item:rd-2}, and for the admissible chain fixed above:
\begin{enumerate}[label=(\alph*),ref=\alph*]
\item\label{item:1662-a} the string has length $m=t+1=1$ and is
  $((2,1,p))$ both at $0$ and at $\xi'$, whether $\cY'(0)$ is
  transformed or renewed.  Hence \Hc{Thm.~16.6(2)} is false;
\item\label{item:1662-b} with renewed chains, even the length-$2$ strings
  agree: both are $((2,1,p),(2,1,1))$.
\end{enumerate}
\end{theorem}

\begin{proof}
\eqref{item:1662-a} By Proposition~\ref{prop:chain}, $t=0$ at $0$, and
also for the renewed chain at $\xi'$, since $n-p>p$.  At $0$,
$\check E(0)=\hat E(0)=E_n$, and at $\xi'$ both the transform and the
renewed $\check E'(0)=\hat E'$ are $E_{n-p}$.  Since $n>p$ and $n-p>p$,
Proposition~\ref{prop:invEk} gives $\Inv=(2,1,p)$ for both.
\eqref{item:1662-b} By
Proposition~\ref{prop:chain}\eqref{item:ch-E1}, applied to $E_n$ and to
$E_{n-p}$, the second entry is $(2,1,1)$ at both points.
\end{proof}

For $E_5$ in characteristic $2$ the strings are $((2,1,2))$, and with
renewed chains $((2,1,2),(2,1,1))$, at the origin and at $\xi'$.

\begin{remark}\label{rem:1662-other}
Two variants behave differently.  Part~(i) and the second half of
part~(ii) are known only in the example $E_5$.
\begin{enumerate}[label=(\roman*),ref=\roman*]
\item\emph{Transformed $i=1$ entry.}  If the string had length $2$, the
  transformed entry for $i=1$ would depend on $I_0$.  For $E_5$
  (Example~\ref{ex:chainE5}) it drops: the transform of
  $E_5^\natural=((x^2,xy^2,y^4),2)$ at $\xi'$ is $((x',y)^2,2)$, with
  $\Inv=(2,0,1,1)$.
\item\emph{Readings \eqref{item:rd-3} and~\eqref{item:rd-4}.}  These depend on
  the members.  For the member on $\{x=0\}$, Proposition~\ref{prop:AREk}
  gives the same values $(1,1)$ and $(1,0,1)$ at $0$ and at $\xi'$,
  transformed or renewed, because $n-p>p$.  For $E_5$ a system of
  generators of $\Cot(\check E(0))$ may also contain $x+y^2$.  The member
  on $\{x+y^2=0\}$ has reduction $((y^4),2)$, and its transform has
  $\Inv=(1,0,1)\ne(1,1)$ (Example~\ref{ex:E5AR}).  Since \cite{Hir17} does
  not say how the members' invariants combine into $\Inv(\cY(i))$, we draw
  no conclusion in these readings.
\end{enumerate}
\end{remark}

\begin{proposition}\label{prop:43renewed}
Under the alternative reading (43) of $\check E$, the renewed string at
$\xi'$ equals the string at $0$ in every reading
\eqref{item:rd-1}--\eqref{item:rd-4}, for corresponding choices.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:43}, (43) gives $\check E(0)\sim((x,y),1)$ at $0$
and $\check E'(0)\sim((x',y),1)$ at $\xi'$.  Every later term of the chain
is built from $\check E(0)$ alone (Definition~\ref{def:Y}).  The germs
$(\mathbb A^2,0,((x,y),1))$ and $(Z',\xi',((x',y),1))$ are isomorphic by
a change of coordinates.  Transporting an admissible choice at $0$ along
this isomorphism gives an admissible choice at $\xi'$ with the same
invariants.  This covers all four readings for every $i\ge1$, and
readings \eqref{item:rd-1}, \eqref{item:rd-3} and~\eqref{item:rd-4} for
$i=0$.  The remaining entry, reading~\eqref{item:rd-2} at $i=0$, is
$\Inv_0(\hat E)=(2,1,p)=\Inv_{\xi'}(\hat E')$ by
Proposition~\ref{prop:invEk}.
\end{proof}

\begin{remark}\label{rem:43-transformed}
Under reading (43) with \emph{transformed} members, H-Theorem~16.6(2),(4)
may hold for $E_n$: the transform of $((x,y),1)$ is $(\cO,1)$, which has
empty singular locus.  But then $\check E$ has forgotten $E$
(Proposition~\ref{prop:43}).  $E'=E_{n-p}$ is still singular at $\xi'$,
with $\Inv_{\xi'}(\hat E')=\Inv_0(\hat E)$, and the renewed string does
not drop (Proposition~\ref{prop:43renewed}).  So this reading gives no
route to H-Theorem~16.13 either.
\end{remark}

\begin{corollary}\label{cor:1613}
Let $n>2p$ with $p\nmid n$.  Under either reading of $\check E$, with
renewed chains and corresponding transported choices, the string in readings~\eqref{item:rd-1}
and~\eqref{item:rd-2} is the same at every one of the
$\lfloor n/p\rfloor$ points blown up in resolving $E_n$
(Proposition~\ref{prop:geomEk}\eqref{item:ek-res}).
\end{corollary}

\begin{proof}
The points blown up carry $E_m$ with $m=n-jp>p$.  Under (44),
Propositions~\ref{prop:invEk} and~\ref{prop:chain} give the same values
for each such $m$ as at $0$.  Under (43), Proposition~\ref{prop:43} gives
$\check E\sim((x,y),1)$ at each point, and the proof of
Proposition~\ref{prop:43renewed} gives the same renewed string.
\end{proof}

So these strings cannot bound the number of applications of
H-Theorem~16.6.  The termination claim of \Hc{Thm.~16.13, p.~87}, ``by
applying Th.~(16.6) \dots\ repeatedly but finitely many times'', is
therefore not justified by these proposed strings.  In the family $E_n$,
the order $c_n=n(p-1)!$ of the coefficient ideal $F_n$ decreases
by $p!$ at each step (Proposition~\ref{prop:geomEk}\eqref{item:ek-res}),
and that quantity is not a component of $\Inv$.  For $E_5$ in
characteristic~$2$ it goes $5\to3\to1$.

\section{Residual order can increase}\label{sec:kangaroo}

\begin{definition}[{after \cite[pp.~6--7]{Hau08}}]\label{def:residual}
Let $g=x^{p^e}+\varepsilon$ with $\varepsilon$ free of $x$, and let $M$
be the largest monomial in the exceptional coordinates dividing
$\varepsilon$.  The \emph{residual order} of $g$ with respect to
$V=\{x=0\}$ is $\ord(\varepsilon/M)$.  Hauser's \emph{shade} is the
maximum of the residual order over hypersurfaces $V$ transversal to the
exceptional divisor; a $V$ attaining it has \emph{weak maximal contact}.
\end{definition}

At the origin, where there is no exceptional divisor, the residual order
of $f_n$ with respect to $\{x=0\}$ is $n$.  After a blowup the
exceptional monomial absorbs the $y$-term, so for $E_n$ the quantity that
drops along the resolution is the order of the coefficient ideal $F_n$,
not the residual order.  The shade is a natural secondary quantity to
test, but it can increase.  Whether it can be combined with the full
string of H-Theorem~16.6 to give a decreasing invariant remains open here.

\begin{example}[{Hauser's kangaroo point \cite[p.~4, \S G p.~16]{Hau08}}]\label{ex:kangaroo}
Let $p=2$ and $f_0=x^2+y^7+yz^4$ on $\mathbb A^3$.  Three point blowups
in the charts $(x,y,z)\mapsto(xy,y,zy)$, $(xz,yz,z)$ and $(xz,yz+z,z)$
give
\[
f_1=x^2+y^5+y^3z^4,\qquad f_2=x^2+y^3z^3(y^2+z^2),\qquad
f_3=x^2+z^6(y^5+y^4+y^3+y^2),
\]
each of order $2$ at the origin $a_i$ of its chart.  At $a_2$ the
exceptional divisors are $\{y=0\}$ and $\{z=0\}$; at $a_3$ the only one
is $\{z=0\}$.  With respect to $\{x=0\}$ the residual parts are
$y^2+z^2$ at $a_2$ (order $2$) and $y^5+y^4+y^3+y^2$ at $a_3$ (order $2$).
With respect to $\{x+\phi=0\}$, $\phi=y^2z^3+yz^3=yz^3(1+y)$, we have
$f_3=(x+\phi)^2+z^6(y^5+y^3)$ and $y^5+y^3=y^3(1+y)^2$, so the residual
order is $3$.  The residual order at the equiconstant point $a_3$ is
thus larger than at $a_2$: $2\to3$.
\end{example}

\begin{proof}
Direct substitution: $f_0(xy,y,zy)=y^2f_1$, $f_1(xz,yz,z)=z^2f_2$, and
$f_2(xz,yz+z,z)=z^2f_3$, using $(y+1)^5+(y+1)^3=y^5+y^4+y^3+y^2$ in
characteristic $2$.  Then $\phi^2=y^4z^6+y^2z^6$.  The exceptional
divisors are read off from the charts.  The computation is reproduced
in \cite[V3]{Dump} and \cite{Checks}.
\end{proof}

Hauser shows that at $a_2$ the residual order with respect to every
hypersurface of weak maximal contact is $2$, so the increase is genuine
\cite[\S G, p.~16]{Hau08}.  He uses $x\mapsto x+yz^3$, which gives
$f_3=x^2+z^6(y^5+y^4+y^3)$.  The hypersurface $\{x+\phi=0\}$ is the
tail obtained by removing the whole square part of
$z^6(y^5+y^4+y^3+y^2)$; we have not checked whether the case analysis
of \Hc{\S9.7} produces exactly this tail.
Moh's bound \cite[Stability Thm., p.~966]{Moh87}, expressed in Hauser's
shade notation \cite[\S B, p.~8]{Hau08}, limits the
increase: $\mathrm{shade}_{a'}f'\le\mathrm{shade}_af+p^{e-1}$ at
equiconstant points for $f=x^{p^e}+y^rg(y)$.  It does not prevent the
increase.

\begin{remark}\label{rem:kangaroo-gap}
The increase shows that shade alone is not a decreasing invariant along
this sequence.  We have not computed the full invariant string of
H-Theorem~16.6 at $a_2$ and $a_3$, so this example does not decide
whether a lexicographic refinement using shade decreases there.  The
preprint does not discuss kangaroo points,
Moh's bound, or any mechanism for a decrease at them.  Hauser reports
that Hironaka's notes, including those of the 2008 lectures, assert that
such points ``can be resolved directly'', and that ``there is no written
proof of this available yet'' \cite[\S H, p.~17]{Hau08}.
\end{remark}

Every infinitely near singular point of $(f_0,2)$ near a point
$\eta\ne0$ of the cusp $\Sing(f_0,2)=\{x=0,\ u=0\}$, $u=y^3+z^2$, lies on
$\{x=0\}$ and on $\{u=0\}$.  By the maximal-contact reasoning that
preceded Proposition~\ref{prop:invEk}, it is natural to expect that $x$
and $u$ lie in $\wp((f_0,2),1)$ near $\eta$, so that the edge data jump
at $0$ and $\Sigma=\{0\}$.  In fact $\wp(E,1)$ has no element of
order $1$ anywhere on the cusp.

\begin{proposition}\label{prop:kangaroo-edge}
Let $E=(f_0,2)$ as in Example~\ref{ex:kangaroo}, and let $C=\{x=u=0\}$,
$u=y^3+z^2$.  For every closed point $\eta\in C$, no element of
$\wp(E,1)_\eta$ has order $1$ at $\eta$.
\end{proposition}

\begin{proof}
We have $f_0=x^2+yu^2$, and $\Diff^{(1)}(f_0)=(f_0,u^2)$, because
$\partial_yf_0=u^2$ and $\partial_xf_0=\partial_zf_0=0$.

\emph{At $\eta=0$.}  For the monomial valuation $v(x)=\lambda\gg0$,
$v(y)=2$, $v(z)=3$ we have $v(f_0)\ge\min(2\lambda,14,14)$ and
$v(u^2)=12$, so $\mu_v\ge7$.  An element $h\in\wp(E,1)$ of order $1$ can
therefore have no linear term in $y$ or $z$, so $h=cx+h_2$ with $c\ne0$
and $h_2\in\mathfrak m^2$.  Take the arc $y=s^2$, $z=s^4$,
$x=s\,u(s)+s^N$ with $u(s)=s^6+s^8$ and $N\gg0$.  Then
$\varphi(f_0)=s^{2N}$, $w(u^2)=12$, and $\mu_w=12$.  Odd powers of $s$
below $s^N$ come only from monomials with an odd power of $x$, and
$x\cdot y^bz^c$ has leading exponent $7+2b+4c$.  So the coefficient of
$s^7$ is $c$, and $w(h)\le7<12$, a contradiction.

\emph{At $\eta\ne0$.}  Here $\eta=(0,y_0,z_0)$ with $y_0^3=z_0^2$ and
$y_0\ne0$.  Let $c_0=y_0^{1/2}$ (residue fields are perfect) and put
$X=x+c_0u$, $U=u$, $W=z-z_0$.  These form a regular system of parameters
at $\eta$, since $\partial_yu=y^2\ne0$ and $\partial_zu=0$.  Moreover
$f_0=X^2+(y-y_0)U^2$.  From $y^3-y_0^3=U+W^2$ we get $y-y_0=e\,(U+W^2)$
with $e$ a unit, so $f_0=X^2+eU^2(U+W^2)$.  For the monomial valuation
$v(X)=\lambda\gg0$, $v(U)=1$, $v(W)=\gamma$ with $0<\gamma<1$,
$\mu_v\ge\min(\lambda,\tfrac32,1+\gamma,2)>\max(1,\gamma)$.  So an
order-$1$ element $h\in\wp(E,1)_\eta$ has the form $h=cX+h_2$ with $c\ne0$
and $h_2\in\mathfrak m_\eta^2$.  Take the arc $y=(c_0+s)^2$, $z=z_0+s^2$,
$x=(c_0+s)u(s)+s^N$.  Then $\varphi(f_0)=s^{2N}$, and
$u(s)=c_0^4s^2+(c_0^2+1)s^4+s^6$ has $w(u)=2$.  So
$\varphi(X)=s\,u(s)+s^N$ has $w(X)=3$ with leading coefficient $c_0^4$,
while $w(U)=w(W)=2$, $w(h_2)\ge4$ and $\mu_w=\min(N,4)=4$.  Hence
$w(h)=3<4$, a contradiction.
\end{proof}

Under reading~(44), $\Sing(\check E)=\Sing(\hat E)$ is the cusp $C$,
which is singular at $0$, whatever the edge data are
(Proposition~\ref{prop:44}).

\begin{question}\label{q:kangaroo}
Is $\Inv_\eta(\hat E)$ constant along the cusp $C$ of
Example~\ref{ex:kangaroo}?
\end{question}

Proposition~\ref{prop:kangaroo-edge} shows only that all $q_j\ge2$ along
$C$.  If $\Inv$ is
constant, then under reading~(43) the Inv-max stratum of $\hat E$ is the
singular curve $C$, so Proposition~\ref{prop:43} does not apply, and the
example becomes a test case for the smoothness assertion
\Hc{Thm.~15.10(3)}.

Under reading~(44) the example bears on \Hc{Thm.~15.10(3)} whatever the
edge data are, since $\Sing(\check E)=C$ is singular.  Suppose
$\{x=0\}$ is taken as the tail hypersurface.  (We have not checked that
some LL-chain along a neighbourhood of $0$ produces it: $f_0-x^2=yu^2$
has order $2$ at $\eta\ne0$, so $f_0$ is not an LL-head along a
neighbourhood.)  Then the reduction of $(f_0,2)$ to $\{x=0\}$ is
$J^\sharp|_{x=0}=(yu^2,u^4)$, whose singular locus is $C$.  The open step
is the next term of the chain at $0$.  Near $\eta\ne0$, where $y$ is a
unit and $E(1)\sim((x^2,u^2),2)$, we have $u\in\wp(E(1),1)$; but $u$ has
order $2$ at $0$.

Example~\ref{ex:kangaroo} and Proposition~\ref{prop:kangaroo-edge} are
in characteristic~$2$.  Moh's bound and Hauser's classification of
kangaroo points concern every characteristic \cite[\S\S B--C]{Hau08}.
We have not checked a kangaroo example for $p>2$ against the invariants
of \cite{Hir17}.

\section{Enclosure of \texorpdfstring{$\Sing(\check E)$}{Sing} by tails}\label{sec:enclosure}

\S10 of \cite{Hir17} asserts that $\Sing(\check E)\cap V$ lies in every
tail hypersurface \Hc{Thm.~10.3, Thm.~10.4, p.~60}, and that the tail
vanishes along every smooth $D\subset\Sing(\check E)$
\Hc{Thm.~10.6, p.~61}.  Permissibility of the reduced centres depends on
these assertions.

\begin{remark}[the proofs]\label{rem:10proofs}
\Hc{Lem.~10.1, p.~59} produces, for each $\eta\in\Sing(\check E)\cap V$, a
modified chain with $y(i,\eta)=y(i)-u(i,\eta)$ whose tail vanishes at
$\eta$.  The modification depends on $\eta$.  The proof of H-Thm.~10.4,
``Lem.~(10.1) applies to every $\eta$'', therefore yields one hypersurface
through each $\eta$, not one hypersurface through all of them.  The
proof of H-Thm.~10.6 replaces $y(j)$ by $y(j)-c(j)$ and asserts that the
tail $g(e)=y(e)$ is unchanged, although by Eq.~(84)(7)--(8) the tail is
$y(e)$ itself.  For a single smooth $D$ a correct argument is available when every
$h(j)$ is chosen with $\ord_Dh(j)\ge p^{e-j}$, as \Hc{Lem.~16.7, p.~85}
asserts is possible.  Indeed $\ord_Dg(0)\ge q$ by Lemma~\ref{lem:sing}.
Inductively, $g(j+1)^p=g(j)-h(j)\in I(D)^{p^{e-j}}$ gives
$g(j+1)\in I(D)^{p^{e-j-1}}$, so in particular $g(e)\in I(D)$.  This handles one
$D$ at a time, not all of $\Sing(\check E)$ at once.
\end{remark}

\begin{question}\label{q:enclosure}
Is the Inv-max stratum of a maximum base-hiked ideal exponent, with
the $\wp$-based edge data of Definition~\ref{def:edge}, always contained
locally in a smooth hypersurface?  (This is the statement of
\Hc{Thms.~10.3--10.4}.)
\end{question}

The following lemma excludes the simplest kind of counterexample:
hypersurfaces $x^2+\varepsilon(y,z,w)$ whose order-$2$ locus contains a
monomial curve along which the tangent cone is the square of a linear
form.  If $\Inv=(4,3,2)$ along such a curve then the tangent cone must
have this shape at every point, since $\inn_\eta f$ lies in the ideal
$(\bar\ell^2)$ generated by the edge algebra.

\begin{lemma}\label{lem:monomial}
Let $p=2$, $f=x^2+\varepsilon$ with $\varepsilon\in K[[y,z,w]]$, and let
$C\colon t\mapsto(t^A,t^a,t^b,t^c)$ with $A,a,b,c\ge1$ and
$\gcd(A,a,b,c)=1$.  Suppose that along $C$ the following vanish: $f$;
the first derivatives $\partial_y\varepsilon,\partial_z\varepsilon,
\partial_w\varepsilon$; and the mixed derivatives $\partial_y\partial_z\varepsilon,
\partial_y\partial_w\varepsilon,\partial_z\partial_w\varepsilon$.  Then
$C\subset\{x=\phi(y,z,w)\}$ for some $\phi\in K[[y,z,w]]$.  In
particular $C$ lies in a smooth hypersurface.
\end{lemma}

\begin{proof}
For a monomial $m=y^iz^jw^k$ let $D(m)=ia+jb+kc$ be its $t$-weight and
$\sigma(m)=\{\ell:\text{the $\ell$-th exponent is odd}\}\subset\{1,2,3\}$
its parity class.  For each weight $D$ and class $\sigma$ let
$S_D(\sigma)$ be the sum of the coefficients of the monomials of
$\varepsilon$ with weight $D$ and class $\sigma$.  There are finitely
many such monomials, since $a,b,c\ge1$.  In characteristic~$2$,
$\partial_y(y^iz^jw^k)=iy^{i-1}z^jw^k$ is nonzero exactly when $i$ is
odd, and similarly for the mixed derivatives.  So the hypotheses say
that, for each $D$, $G_D(T)=\sum_{\sigma\supset T}S_D(\sigma)$ vanishes
for $1\le|T|\le2$, and $G_D(\emptyset)=[D=2A]$, because
$\varepsilon(C(t))=t^{2A}$.  M\"obius inversion in characteristic $2$
gives $S_D(\sigma)=\sum_{T\supset\sigma}G_D(T)$.  Hence all seven
classes $\sigma\ne\emptyset$ have the common sum $s_D=G_D(\{1,2,3\})$,
and $S_D(\emptyset)=[D=2A]+s_D$.

\emph{Case $s_D=0$ for all $D$.}  Let $\varepsilon_0$ be the part of
$\varepsilon$ with all exponents even.  Since $K$ is perfect,
$\varepsilon_0=\phi^2$.  The rest of $\varepsilon$ vanishes on $C$
weight by weight, so $\phi(C(t))^2=\varepsilon_0(C(t))=t^{2A}$.  Hence
$\phi(C(t))=t^A$, and $C\subset\{x=\phi\}$.

\emph{Case $s_D\ne0$ for some $D$.}  Then every class has a monomial of
weight $D$.  The classes $\{1\}$, $\{2\}$, $\{3\}$ and $\{1,2\}$ give
$D\equiv a\equiv b\equiv c$ and $D\equiv a+b\pmod2$, so $a,b,c$ are
even, and $A$ is odd since the gcd is $1$.  Apply the second Hasse
derivative $D_t^{(2)}$ to $\varepsilon(C(t))=t^{2A}$.  By the chain rule,
\[
D_t^{(2)}(\varepsilon\circ C)=\sum_j(\partial_j\varepsilon)(C)\,D^{(2)}_tC_j
+\sum_{i<j}(\partial_i\partial_j\varepsilon)(C)\,C_i'C_j'
+\sum_j(\partial_j^{(2)}\varepsilon)(C)\,(C_j')^2 .
\]
This vanishes, because the first and mixed derivatives vanish on $C$
and $C_j'=a_jt^{a_j-1}=0$ for the even exponents $a_j\in\{a,b,c\}$.  But
$D_t^{(2)}t^{2A}=\binom{2A}{2}t^{2A-2}=A(2A-1)t^{2A-2}\ne0$, since $A$
is odd.  This is a contradiction.
\end{proof}

Lemma~\ref{lem:monomial} and its proof use $p=2$: they rest on the
parity classes and on $\binom{2A}{2}=A(2A-1)$.  We do not know an analogue
for $p>2$.

\begin{evidence}\label{ev:search}
Exhaustive $\mathbb F_2$-linear searches for $f=x^2+\varepsilon$ with
monomials of degree $3$ to $10$, and monomial curves of embedding
dimension $4$ with $A,a,b,c<24$, found no solution \cite[search scripts]{Dump},
as Lemma~\ref{lem:monomial} predicts.
\end{evidence}

\begin{remark}\label{rem:tangency}
For a non-monomial curve $C$ with tangent cone
$\inn_\eta f=\ell_\eta^2$ at each point $\eta\in C$, the same Hasse
computation gives the tangency condition
$x'(t)^2=\sum_j(\partial_j^{(2)}\varepsilon)(C(t))\,C_j'(t)^2$.  It says
that the tangent line of $C$ lies in $\ker\ell_\eta$.  This condition
alone does not force $C$ into a smooth hypersurface: in characteristic
$2$ the curve $(t^2,t^3)$ has tangent in $\ker\bar x$ everywhere but does
not lie in $\{x=0\}$.  So the shape of a possible counterexample to
Question~\ref{q:enclosure} beyond Lemma~\ref{lem:monomial} remains
unclear.
\end{remark}

\section{Further located defects}\label{sec:further}

The acknowledgments mention ``multiple proof-reading and
misprints-checking'' \Hc{\S1.1, p.~4}.  It is natural to expect the text
to be complete.  In fact it is not.

\begin{observation}\label{obs:truncated}
Two proofs in \cite{Hir17} end mid-sentence: the proof of
\Hc{Thm.~14.4, p.~69} ends ``Infer to Lem.~(5.9) of \S5.  It is
important to note that the'', and the proof of \Hc{Lem.~14.5, p.~70}
ends with the induction hypothesis stated and nothing proved.
\end{observation}

\begin{observation}\label{obs:defects}
The following statements of \cite{Hir17} are misstated, garbled, or
have proofs with gaps.  Item~\eqref{item:d-86} is stated without
verification (see \S\ref{sec:ai}).
\begin{enumerate}[label=(\arabic*),ref=\arabic*]
\item\label{item:d-715} \Hc{Cor.~7.15, p.~40}: ``$\partial_j(x-\rho^N(a_N))^\alpha=\partial_j(x^\alpha)$''
  is false for values, since in characteristic $2$
  $\partial_x(x+c)^3=(x+c)^2\ne x^2$.  It is true for the operators with
  respect to $x$ and $x-a$.
\item \Hc{Lem.~5.6, p.~27}: the displayed proof uses the Leibniz
  inclusion in the wrong direction.  The conclusion is trivially true by
  Theorem~\ref{thm:nega}.
\item \Hc{Lem.~3.14, p.~12} and \Hc{Lem.~5.9(4), p.~28}: the proofs or
  statements are textual fragments.  H-Lemma~3.14 follows from the
  construction of \Hc{Lem.~15.3, p.~75}.
\item \Hc{Defs.~4.14, 4.18, pp.~22--23}: ill-typed as printed
  (Reading~\ref{read:cot}).
\item \Hc{Thm.~14.6, p.~70}, second line, ``$S(T(\check E),1)\subset
  I(\Sing(\check E))\mathrm{Bl}(Z)$'', compares a set of LSBs with a
  module.  Its proof invokes ``the rule of transformation of the
  negative degree parts'', which is Eq.~(59) (Theorem~\ref{thm:59}).
\item \Hc{Rem.~9.11(5)--(7), p.~51}: ``$(h^\flat)^k$'' must mean
  iteration, not power.  As a power it does not remove the top monomial:
  for $g=x^2+y^3z+z^4$ one has $h^\flat(\varepsilon)=y^3z$, and
  $\varepsilon-(y^3z)^2$ still contains $y^3z$.
\item\label{item:d-916} \Hc{Lem.~16.5, p.~83}: $s$ is defined as ``the
  shortest length of those subsystems of $H$ having non-empty
  intersection'', which is $1$ whenever some $\Gamma_i\neq\emptyset$.  The
  intended definition uses subsystems $C$ with $a(C)\ge b$.
\item\label{item:d-86} \Hc{Thms.~8.6--8.7, pp.~44--45}: the
  ``lexicographical induction'' extracting coefficients by
  $\partial^{(\theta)}h$ ignores the contributions of monomials
  $x^{\theta'}$ with $\theta'\in\theta+\mathbb Z^{\dim Z}_{\ge0}$.
\end{enumerate}
\end{observation}

\section{Open questions}\label{sec:open}

\begin{question}\label{q:plat}
Does the chain $\cY(0)\rightsquigarrow\cY(1)\rightsquigarrow\cdots$
always stabilise with a smooth terminal plat (\Hc{Thm.~15.10(3)}), under
some reading of $\check E$ that does not degenerate in the sense of
Propositions~\ref{prop:44}--\ref{prop:43}?
\end{question}

\begin{question}\label{q:71}
Is \Hc{Thm.~7.1} (non-increase of $\Inv$ at points of $\pi^{-1}(\xi)$ for
the $\wp$-based edge data) true?
\end{question}

A test of the analogous statement for the tangent cone is described in
\S\ref{sec:ai}.

It is natural to expect that $\Inv$ is computable from the tangent cone.
The candidate counterexample, $x\in\wp(E_5,1)$, is false
(Proposition~\ref{prop:invEk}), and for $E_n$ the edge data and the
tangent cone agree.  So the expectation remains open.

\begin{question}\label{q:tangentcone}
Is there a maximum base-hiked ideal exponent whose edge data $G$ at a
point is not determined by its tangent cone there?
\end{question}

\begin{question}\label{q:canonical}
Is there a canonical ideal exponent $\check E$, with finitely generated
$\wp(\check E)$, that retains $\hat E$ and has singular locus the
Inv-max stratum?
\end{question}

By Proposition~\ref{prop:43} the two obvious choices fail for smooth
$\Sigma$: the maximal one forgets $\hat E$, and $\hat E\cap(I(\Sigma),1)$
coincides with it.

\begin{question}\label{q:real}
Is there an invariant that decreases strictly through kangaroo points in
all dimensions?
\end{question}

This is the open problem itself; nothing in \cite{Hir17} bears on it.

\begin{remark}[on repairability]\label{rem:dichotomy}
It is natural to ask whether the technique of \cite{Hir17} is either
repairable or demonstrably irreparable.  This is a false dichotomy.  By
Theorem~\ref{thm:nega} the LL-chain reduces to writing $g=y^q+\varepsilon$
and removing the $p$-th-power part of $\varepsilon$; the tails are
therefore hypersurfaces of weak maximal contact chosen in coordinates.
Theorem~\ref{thm:1662} and Corollary~\ref{cor:1613} show that the
invariant built from them does not decrease.  Example~\ref{ex:kangaroo}
shows that the natural secondary invariant can increase.  What remains
after the false steps are removed is Question~\ref{q:real}.  No proof is
known that every refinement of the edge data fails, so ``demonstrably
irreparable'' is not established either.
\end{remark}

\section{Context: local repairs and correct parts}\label{sec:repairs}

This section lists, without proof, local repairs and parts of
\cite{Hir17} that appear correct.  It is context only, and none of it
repairs the failures of \S\S\ref{sec:nega}--\ref{sec:mainI}.  Its
provenance is recorded in \S\ref{sec:ai}.

\subsection*{Local repairs}
\begin{itemize}
\item read H-Defs.~4.14 and~4.18 as in Reading~\ref{read:cot};
\item restrict the second sentence of H-Thm.~6.1 to $d$ divisible by the
  hike degree;
\item prove H-Lem.~3.14 by the construction of H-Lem.~15.3, and state
  H-Cor.~7.15 for operators;
\item define $s$ in H-Lem.~16.5 through subsystems with $a(C)\ge b$;
\item prove H-Thm.~10.6 for one smooth $D$ as in Remark~\ref{rem:10proofs}.
\end{itemize}
The natural repair of H-\S6.2, $\check E:=\hat E\cap(I(\Sigma),1)$, is not a
repair (Remark~\ref{rem:43repair}).

\subsection*{Parts that appear correct}
These are: the numerical exponent theorem
(H-Thm.~3.15 with H-Prop.~3.26); H-Thms.~4.5 and~6.3, which we used in
\S\ref{sec:nega}; H-Lems.~7.3--7.5; H-Thm.~7.1, whose proof is only
sketched (Question~\ref{q:71}); H-Prop.~9.15; H-Thm.~9.18 and H-Cor.~9.19;
H-Thm.~14.8; H-Lems.~15.2--15.3; and, as strategies, H-Thm.~16.4 (``Theorem
$\Delta$'') and H-Lem.~16.5.  Of these, only H-Thms.~4.5 and~6.3 are used
here.  H-Theorem~4.5 is proved in \S\ref{sec:objects}.  H-Theorem~6.3 is
used only in the second proof of Theorem~\ref{thm:nega}, and the first
proof does not need it.

\subsection*{What survives}
The parts of \cite{Hir17} that survive the counterexamples are its
foundational ones, and none of them reaches resolution.
\begin{enumerate}[label=(\roman*)]
\item The algebraic theory of $\wp(E)$: the numerical exponent theorem,
  H-Thms.~4.5 and~6.3, and the transformation lemmas H-Lems.~7.3--7.5,
  with H-Thm.~7.1 pending Question~\ref{q:71}.  All of it rests on
  H-Thm.~4.4, the agreement of the geometric and algebraic definitions
  of $\wp$, which is imported from \cite{Hir03} and which we have not
  checked (Remark~\ref{rem:disjunction}).
\item The reduction of resolution to a decreasing invariant: H-Thm.~16.4
  and H-Lem.~16.5 are correct as strategies, but they assume the
  termination step that \S\ref{sec:mainI} refutes.
\end{enumerate}
The new parts do not survive.  By Theorem~\ref{thm:nega} the LL-chain
removes the $p$-th-power part of $\varepsilon$ in $g=y^q+\varepsilon$,
so its tails are hypersurfaces of weak maximal contact chosen in
coordinates.  The invariant built from them does not drop
(Corollary~\ref{cor:1613}), the natural secondary invariant can increase
(Example~\ref{ex:kangaroo}), and the natural repair of core focusing is
degenerate (Remark~\ref{rem:43repair}).  What remains is
Question~\ref{q:real}, together with Question~\ref{q:canonical}.

\appendix
\section{Token accounting}\label{app:tokens}
The master token ledger records 1,801,828 tokens for the priced
\texttt{harvest-dumps} rows available on 26 October 2026.  This is a
lower bound on that workflow's usage: its first coordinator segment,
some final review rounds, and the caller were not recorded.  The
priced rows were produced with \texttt{claude-opus-5-5} in Claude Code.
The recorded aggregates do not separate input, output, and cache-read
tokens, so those classes below are estimated rather than measured.
The breakdown is 721,704 for the resumed coordinator segment, 248,350 for
the outline reviewer, 387,996 and 215,008 for the presentation
reviewers before and after restructuring, and 228,770 for the
integrated reviewer through round~2.  The ledger estimated a
\$1.6216 token charge for these rows using an assumed 90/8/2 split
among cache-read, input, and output tokens and rates checked on
23 October 2026.  This is an estimate, not a bill.  The
\texttt{frontier-dump} workflow, later review rounds, and the 26 October
Codex revisions are not included in that subtotal because comparable
usage measurements are unavailable.

\bibliographystyle{amsalpha}
\bibliography{references}

\end{document}